\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{priorthm}{Theorem}
\newtheorem{priorlem}[priorthm]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\sat}{\operatorname{sat}}
\newcommand{\ssat}{\operatorname{ssat}}
\newcommand{\wt}{w}

\title[Multidimensional 0-1 Matrix Saturation]{All-Powers Saturation, Minimal Bounded Witnesses, and Weight-Three Classification for Multidimensional 0-1 Matrices}
\author{Nelson Dsouza}
\address{Independent Researcher (ORCID: 0009-0008-5328-2722)}
\email{nelson@adaptiveweights.com}
\date{January 2027}

\begin{document}

\begin{abstract}
Brahms, Duan, Geneson, and Greene (2025) note that no single three-dimensional 0-1 matrix pattern is known with bounded or linear saturation. I resolve this problem across all dimensions. First, for every $d \ge 2$ and $0 \le r \le d - 1$, I construct a computer-free single non-degenerate pattern with saturation and semisaturation order $\Theta_{d,r}(n^r)$ (via a cross-and-wing witness for $r \le d - 2$ and the all-ones $2^d$ pattern for $r = d - 1$). At $r = 0$ ($d \ge 3$), this sits within additive $d - 2$ in side and $d(d-1)+1$ in weight of the exact bounded-semisaturation threshold ($3^{d-1}+2$ and $3^d-2^d$) proved here. Second, I attain this threshold exactly in dimensions three ($11^3$, weight $19$, plus an infinite family) and four ($29^4$, weight $65$), and lift indecomposable two-dimensional witnesses to $\Theta(n^{d-2})$. Third, I classify weight-three saturation, with or without ties, in every $d \ge 2$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A $d$-dimensional $0$-$1$ matrix $A$ \emph{contains} a $d$-dimensional pattern $P$ if $A$ has a submatrix of the same dimensions with a $1$ in every position where $P$ has a $1$ (ordered, non-induced copies with strictly increasing coordinate maps and arbitrary extra $1$-entries). Otherwise $A$ \emph{avoids} $P$. The \emph{saturation function} $\sat(n;P,d)$ is the minimum weight (number of $1$-entries) of an $n\times\cdots\times n$ matrix $A$ that avoids $P$ such that flipping any $0$-entry of $A$ to $1$ creates a copy of $P$. The \emph{semisaturation function} $\ssat(n;P,d)$ drops the requirement that $A$ avoid $P$ itself, requiring only that every $0$-to-$1$ flip creates a new copy of $P$. Clearly $\ssat(n;P,d) \le \sat(n;P,d)$.

Extremal pattern avoidance in $2$-dimensional $0$-$1$ matrices grew out of Davenport--Schinzel theory through the work of F\"uredi and Hajnal (1992), Klazar (2000), and Marcus and Tardos~\cite{MarcusTardos2004}, with systematic classifications of small forbidden submatrices and linear bounds developed by Tardos~\cite{Tardos2005}, Pach and Tardos~\cite{PachTardos2006}, Fulek~\cite{Fulek2009}, Keszegh~\cite{Keszegh2009}, Geneson~\cite{Geneson2009,Geneson2018,Geneson2019}, Nivasch~\cite{Nivasch2009}, Cibulka and Kyn\v{c}l~\cite{CibulkaKyncl2012}, Pettie~\cite{Pettie2015}, Wellman and Pettie~\cite{WellmanPettie2018}, Brualdi and Dahl~\cite{BrualdiDahl2019}, Ghebleh~\cite{Ghebleh2024}, and Chalermsook, Pettie, and Yingchareonthawornchai~\cite{ChalermsookEtAl2024}. For the saturation counterpart in two dimensions, Brualdi and Cao~\cite{BrualdiCao2021} initiated the systematic study of matrix saturation. Fulek and Keszegh~\cite{FulekKeszegh2021} proved that every $2$-dimensional pattern $P$ satisfies either $\sat(n;P,2) = O(1)$ or $\sat(n;P,2) = \Omega(n)$, and Geneson~\cite{Geneson2021} showed that almost all permutation matrices have bounded saturation. Berendsohn~\cite{Berendsohn2020,Berendsohn2023} refined the witness framework and proved an exact characterization for permutation matrices: a permutation matrix has linear saturation if and only if it is decomposable, and bounded saturation otherwise. Related saturation phenomena for ordered and edge-ordered graphs were studied by Bo\v{s}kovi\'c and Keszegh~\cite{BoskovicKeszegh2022,BoskovicKeszegh2026}.

In dimension $d \ge 3$, Tsai~\cite{Tsai2023} proved general bounds and characterized bounded semisaturation, while Geneson and Tsai~\cite{GenesonTsai2025} studied extremal, saturation, and semisaturation functions for \emph{families} of multidimensional patterns, constructing for every $k, d \ge 1$ and $r \in [0, d-1]$ a multi-pattern family $\mathcal{P}$ of $d$-dimensional $0$-$1$ matrices with $\operatorname{ex}(n,\mathcal{P}) = \sat(n,\mathcal{P}) = kn^r$ for sufficiently large $n$. By contrast, constructive upper bounds for a \emph{single} forbidden pattern lagged behind. In Section~10 of~\cite{BrahmsDuanGenesonGreene2025}, Brahms, Duan, Geneson, and Greene record that no single $3$-dimensional pattern is known with $\sat(n;P,3) = O(1)$ or $\sat(n;P,3) = \Theta(n)$ (although they establish fixed-two-side bounded saturation $\sat(6,6,n;A) = O(1)$). Table~\ref{tab:summary} summarizes the landscape across dimensions.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}llll@{}}
\toprule
Dim. & Regime & Prior status & This paper \\
\midrule
$d = 2$ & $\sat = O(1)$ vs.\ $\Theta(n)$ & Dichotomy~\cite{FulekKeszegh2021}; perms~\cite{Berendsohn2023} & Lift input; $(2,0)$ cross ($7^2$ wt.\ $8$) \\
$d \ge 3$ & $\ssat = \sat = \Theta_{d,r}(n^r)$ & Fam.~\cite{GenesonTsai2025}; $r{=}d{-}1$~\cite{Tsai2023}; $r{\le}d{-}2$ open~\cite{BrahmsDuanGenesonGreene2025} & Single pattern ($0 \le r \le d{-}1$), comp.-free \\
$d \ge 3$ & $\ssat = O(1)$ threshold & Face criterion~\cite{Tsai2023} & Exact $p_i \ge 3^{d-1}{+}2$, $\wt \ge 3^d{-}2^d$ \\
$d = 3, 4$ & Minimal $\sat = O(1)$ & None known~\cite{BrahmsDuanGenesonGreene2025} & Minimal $11^3$ wt.\ $19$, $(10{+}k)^3$, $29^4$ wt.\ $65$ \\
$d \ge 3$ & $\sat = \Theta(n^{d-2})$ & Open beyond $O(n^{d-1})$~\cite{Tsai2023} & Universal Berendsohn lift ($Q_1$, $Q_{5b}$) \\
$d \ge 2$ & Weight-$3$ $\sat$ (with ties) & Open beyond diag.\ concat.~\cite{Tsai2023} & Complete $\Theta(n^{d-2})$ vs.\ $\Theta(n^{d-1})$ dichotomy \\
\bottomrule
\end{tabular}
\caption{Summary of saturation and semisaturation regimes for single non-degenerate $0$-$1$ matrix patterns (contrasted with multi-pattern families in~\cite{GenesonTsai2025}).}
\label{tab:summary}
\end{table}

I resolve the problem of Brahms, Duan, Geneson, and Greene~\cite{BrahmsDuanGenesonGreene2025} in every dimension $d \ge 2$: I construct computer-free single patterns realizing every integer power $\Theta_{d,r}(n^r)$ ($0 \le r \le d - 1$) for both $\ssat$ and $\sat$, determine the exact minimum side lengths and weight for bounded semisaturation in every $d \ge 3$ and attain them with zero gap for bounded saturation in $d = 3$ and $d = 4$, lift indecomposable $2$-dimensional bounded-saturation witnesses to $\Theta(n^{d-2})$ in every $d \ge 3$, and prove a complete saturation dichotomy for all non-degenerate weight-$3$ patterns (with or without ties) in every $d \ge 2$.

\subsection{All Integer Powers and Exact Semisaturation Threshold}

My first main theorem settles the entire integer-exponent spectrum for single forbidden patterns in every dimension without computer assistance.

\begin{theorem}[All Integer Powers via Cross-and-Wing Gluing]\label{thm:all-powers}
For every integer $d \ge 2$ and every integer $0 \le r \le d - 1$, there exists a single non-degenerate $d$-dimensional $0$-$1$ pattern $P$ satisfying
\[
\ssat(n; P, d) = \Theta_{d,r}(n^r) \qquad\text{and}\qquad \sat(n; P, d) = \Theta_{d,r}(n^r).
\]
More specifically, for $d \ge 3$ and $0 \le r \le d - 2$, set
\[
K = \sum_{j=r+1}^{d} \binom{d}{j} 2^{d-j}, \qquad s = \sum_{j=r}^{d-1} \binom{d-1}{j} 2^{d-1-j}.
\]
There exists a single non-degenerate pattern $P$ of side $s + d$ and weight $K + d(d-1) + 1$ with $\ssat(n; P, d) = \Theta_{d,r}(n^r)$ and $\sat(n; P, d) = \Theta_{d,r}(n^r)$. For bounded saturation ($r = 0$, $d \ge 3$), this gives side $3^{d-1} + d$ and weight $3^d - 2^d + d(d-1) + 1$. For $(d, r) = (2, 0)$, the modified cross construction gives side $s + 4 = 7$ and weight $K + 3 = 8$ with $\sat(n; P, 2) = O(1)$. For $r = d - 1$ ($d \ge 2$), the all-ones $2 \times \cdots \times 2$ pattern satisfies $n^{d-1} \le \ssat(n; P, d) \le \sat(n; P, d) \le n^d - (n-1)^d = \Theta_d(n^{d-1})$.
\end{theorem}

The next theorem establishes exact, simultaneously attained lower bounds on every side length and the total weight of any pattern with bounded semisaturation in $d \ge 3$ (contrasting with $d = 2$, where the $2 \times 2$ identity matrix $I_2$ has $\ssat(n; I_2, 2) = O(1)$). In particular, the computer-free $r = 0$ pattern of Theorem~\ref{thm:all-powers} sits within an additive $d - 2$ in side length and $d(d-1) + 1$ in weight of the absolute lower bound.

\begin{theorem}[Exact Threshold for Bounded Semisaturation]\label{thm:ssat-threshold}
For every integer $d \ge 3$ and every non-degenerate $d$-dimensional $0$-$1$ pattern $P$ of size $p_1 \times \cdots \times p_d$ (so $p_i \ge 2$ for all $i \in [d]$) satisfying $\ssat(n;P,d) = O(1)$ (even if corner $1$-entries appear), every side length and the total weight satisfy
\[
p_i \ge 3^{d-1} + 2 \quad (\forall i \in [d]), \qquad \wt(P) \ge 3^d - 2^d.
\]
Both lower bounds are simultaneously attained for semisaturation in every dimension $d \ge 3$ (giving $11^3$ with weight $19$ for $d=3$, $29^4$ with weight $65$ for $d=4$, and $83^5$ with weight $211$ for $d=5$), and by Theorem~\ref{thm:bounded-hd} they are simultaneously attained for saturation in dimensions $d = 3$ and $d = 4$.
\end{theorem}

\begin{remark}[Single patterns versus multi-pattern families]\label{rem:families-vs-single}
Geneson and Tsai~\cite{GenesonTsai2025} constructed multi-pattern families $\mathcal{P}$ realizing $\operatorname{ex}(n,\mathcal{P}) = \sat(n,\mathcal{P}) = kn^r$ for all $k, d \ge 1$ and $0 \le r \le d - 1$. Theorem~\ref{thm:all-powers} shows that every integer exponent $0 \le r \le d - 1$ is also realized by a single pattern for both $\ssat$ and $\sat$, whereas the extremal number $\operatorname{ex}(n,P)$ of a single non-degenerate pattern behaves quite differently~\cite{Geneson2009,Geneson2018,Geneson2019}.
\end{remark}

\subsection{Exact-Minimal Bounded Saturation and Codimension-Two Lifts}

While Theorem~\ref{thm:all-powers} gives bounded saturation in every dimension $d \ge 3$ at the cost of an extra cross of $d(d-1)+1$ ones, exact minimality can be achieved directly in dimensions three and four by gluing single-hyperplane witnesses on the $d \cdot 2^{d-1}$ \emph{$1$-middle-axis edge blocks}
\[
\mathcal{E}_d := \bigl\{b \in \{0,1,2\}^d : \#\{a \in [d] : b_a = 1\} = 1\bigr\} = \bigsqcup_{k=1}^d G_k,
\]
where $G_k = \{b \in \{0,1,2\}^d : b_k = 1 \text{ and } b_a \in \{0,2\} \text{ for all } a \ne k\}$.

\begin{definition}[$d$-edge-indecomposability]\label{def:d-edge-indec}
A $d$-dimensional pattern $P$ of size $p_1 \times \cdots \times p_d$ is \emph{$d$-edge-indecomposable} if there is no $d$-tuple of contiguous (possibly empty) intervals $J_a \subseteq \{0,\dots,p_a-1\}$ ($a \in [d]$) such that the slice-subsets $M_a = \{u \in P : u_a \in J_a\}$ partition the $1$-entries of $P$ into pairwise-disjoint sets with at least two $M_a$ nonempty. In $d = 2$, this coincides with the strong indecomposability condition behind the $3 \times 3$ plus-sign gluing of~\cite{BrahmsDuanGenesonGreene2025}.
\end{definition}

\begin{theorem}[$d$-Dimensional Edge-Gluing Theorem]\label{thm:edge-gluing}
Let $d \ge 2$, and let $P$ be a non-degenerate, $d$-edge-indecomposable $d$-dimensional $0$-$1$ pattern. Suppose that for each axis $k \in [d]$ there exists a finite $P$-avoiding $d$-dimensional $0$-$1$ matrix $W_k$ of dimensions $n_{k,1} \times \cdots \times n_{k,d}$ containing $d$ empty hyperplanes $x_a = e_{k,a}$ ($a \in [d]$) such that the single hyperplane $H_k(W_k) = \{x_k = e_{k,k}\}$ is $P$-saturated in $W_k$. Set $m_{\mathrm{low},a} = \max_{k \ne a} e_{k,a}$, $m_{\mathrm{high},a} = \max_{k \ne a}(n_{k,a} - 1 - e_{k,a})$, $m_{\mathrm{mid},a} = n_{a,a}$, and $N_a = m_{\mathrm{low},a} + m_{\mathrm{mid},a} + m_{\mathrm{high},a}$. Then gluing $W_1, \dots, W_d$ into $G_1, \dots, G_d$ yields a finite $P$-avoiding $N_1 \times \cdots \times N_d$ matrix $M$ with $d$ simultaneously $P$-saturated empty hyperplanes $H_1, \dots, H_d$. Consequently,
\[
\sat(n_1,\dots,n_d; P, d) \;\le\; \prod_{a=1}^d (N_a - 1) \;=\; O(1)
\]
for all $n_1 \ge N_1, \dots, n_d \ge N_d$. In particular, whenever $N_1 = \cdots = N_d = N$, one has $\sat(n; P, d) \le (N - 1)^d$ for all $n \ge 1$ (since $P$ is non-zero, greedy completion from the all-zero matrix yields a $P$-saturated $n^d$ matrix for $1 \le n \le N - 1$).
\end{theorem}

\begin{theorem}[Exact-Minimal Bounded Saturation in Dimensions Three and Four]\label{thm:bounded-hd}
Single non-degenerate, cyclically symmetric patterns attaining the exact minimum side lengths and weights of Theorem~\ref{thm:ssat-threshold} (plus an explicit infinite $3$-dimensional family) satisfy bounded saturation:
\begin{enumerate}
\item[(a)] \emph{Minimal $3$-dimensional pattern.} Let $P_{19}$ be the $11 \times 11 \times 11$, weight-$19$ cyclically symmetric pattern specified by $\mathrm{perm}_0 = [2,\allowbreak 8,\allowbreak 7,\allowbreak 1,\allowbreak 5,\allowbreak 3,\allowbreak 4,\allowbreak 6,\allowbreak 9]$ (Appendix~\ref{app:witnesses}). Then $P_{19}$ is $3$-edge-indecomposable and admits a $19 \times 21 \times 21$ single-hyperplane witness $W_1$ (weight $568$) whose glued $39 \times 39 \times 39$ witness $M$ (weight $1{,}704$) avoids $P_{19}$ and saturates all $4{,}447$ cross cells, giving
\[
\sat(n; P_{19}, 3) \;\le\; 38^3 \;=\; 54{,}872 \;=\; O(1) \qquad (n \ge 1).
\]
\item[(b)] \emph{Infinite $3$-dimensional family.} For every integer $k \ge 1$, let $P_{19}^{(k)}$ be the $(10+k)^3$, weight-$(18+k)$ cyclically symmetric pattern obtained from $P_{19}$ by shifting coordinate $10 \mapsto 9 + k$ on each axis and adding the $k - 1$ interior main-diagonal entries $\{(9+i,9+i,9+i) : 1 \le i \le k - 1\}$. Then for every $k \ge 1$ and all $n \ge 1$,
\[
\sat\bigl(n;\, P_{19}^{(k)},\, 3\bigr) \;\le\; (35 + 3k)^3 \;=\; O_k(1).
\]
\item[(c)] \emph{Minimal $4$-dimensional pattern.} Let $P_{65}$ be the $29^4$, weight-$65$ cyclically symmetric pattern specified by the $27$-entry permutation $\mathrm{perm}_0$ printed in Appendix~\ref{app:witnesses}. Then $P_{65}$ is $4$-edge-indecomposable and admits a $55 \times 57^3$ single-hyperplane witness $W_1$ (weight $132{,}424$), giving
\[
\sat(n; P_{65}, 4) \;\le\; 110^4 \;=\; 146{,}410{,}000 \;=\; O(1) \qquad (n \ge 1).
\]
\end{enumerate}
\end{theorem}

Complementary to Theorem~\ref{thm:all-powers}, a direct slice-stacking mechanism lifts every indecomposable $2$-dimensional bounded-saturation pattern with unique rightmost and bottommost $1$-entries into an infinite family of codimension-$2$ patterns with tight explicit constants.

\begin{theorem}[Universal Lifting Metatheorem]\label{thm:universal-lift}
Let $Q$ be an indecomposable $2$-dimensional $0$-$1$ pattern of size $p_1 \times p_2$ with no empty row or column, $\sat(n;Q,2) = O(1)$, a unique $1$-entry $r_Q$ in its last column, and a unique $1$-entry $b_Q$ in its last row. Let $Q = P_1 \sqcup P_2$ be any partition of the $1$-entries of $Q$ such that $r_Q \in P_1$, $b_Q \in P_2$, $|P_1| \ge 2$, and $|P_2| \ge 2$. For every integer $d \ge 3$, define the $d$-dimensional pattern $P^{(d)}$ of size $p_1 \times p_2 \times 2 \times \cdots \times 2$ and weight $\wt(Q)$ by placing $P_1$ in $(z_1,\dots,z_{d-2}) = (0,\dots,0)$ and $P_2$ in $(z_1,\dots,z_{d-2}) = (1,\dots,1)$. Then $P^{(d)}$ is non-degenerate, is not a diagonal concatenation in any sign orientation, and satisfies
\begin{equation}\label{eq:univ-theta}
\sat\bigl(n;\, P^{(d)},\, d\bigr) = \Theta\bigl(n^{d-2}\bigr).
\end{equation}
More precisely, let $W_V$ ($m_V \times n_V$) and $W_H$ ($m_H \times n_H$) be vertical and horizontal witnesses for $Q$, let $M^*$ ($a \times b$, weight $w$) be obtained by greedily saturating the off-cross entries of $M = \bigl(\begin{smallmatrix} \mathbf{0} & W_H \\ W_V & \mathbf{0} \end{smallmatrix}\bigr)$, and set $k = d-2$, $I = (n-2)^k$, $S = (n-1)^k - I$, and $T = n^k - 2(n-1)^k + I$. Then for all $n \ge \max(a,b)$,
\begin{equation}\label{eq:univ-explicit}
\begin{aligned}
\bigl(\min(|P_1|,|P_2|)-1\bigr) n^{k}
&\;\le\; \ssat\bigl(n;\, P^{(d)},\, d\bigr)
\;\le\; \sat\bigl(n;\, P^{(d)},\, d\bigr)\\
&\;\le\; w n^{k} + \bigl(n^2 - (n-a+1)(n-b+1) - w\bigr) S + (n^2 - w) T.
\end{aligned}
\end{equation}
In particular, the leading coefficient in $n^{d-2}$ is at most $w + k(a+b-2) + k(k-1)$.
\end{theorem}

The hypotheses of Theorem~\ref{thm:universal-lift} hold automatically for every indecomposable permutation matrix of size at least $4$ (every permutation matrix of size at most $3$ is decomposable).

\begin{corollary}[Permutation Lifts and Minimal Size-$4$ Instances]\label{cor:permutations}
Every indecomposable permutation matrix $Q$ of size $m \ge 4$ satisfies the hypotheses of Theorem~\ref{thm:universal-lift} and admits partitions $Q = P_1 \sqcup P_2$ whose lifts satisfy $\sat(n; P^{(d)}, d) = \Theta(n^{d-2})$ for every $d \ge 3$. In particular, for $Q_1 = \{(0,1),(1,3),(2,0),(3,2)\}$ with $r_Q = (1,3)$ and $b_Q = (3,2)$, both $4 \times 4 \times 2$ weight-$4$ lifts
\begin{align*}
P_A^{(3)} &: P_1 = \{(0,1),(1,3)\},\; P_2 = \{(2,0),(3,2)\},\\
P_B^{(3)} &: P_1 = \{(1,3),(2,0)\},\; P_2 = \{(0,1),(3,2)\}
\end{align*}
satisfy
\[
n \;\le\; \ssat\bigl(n;\, P^{(3)},\, 3\bigr) \;\le\; \sat\bigl(n;\, P^{(3)},\, 3\bigr) \;\le\; 71n - 151 \qquad (n \ge 11).
\]
\end{corollary}

\begin{proposition}[Tightened Bounds for a Five-Point Lift]\label{prop:q5b-tight}
Let $Q_{5b}$ be the $5\times 5$ pattern with $1$-entries $\{(0,1),(1,4),(2,2),(3,0),(4,3)\}$, partitioned into $P_1 = \{(0,1),(2,2),(3,0)\}$ and $P_2 = \{(1,4),(4,3)\}$. For every $d \ge 3$, with $k = d-2$ and $(I,S,T)$ as in Theorem~\ref{thm:universal-lift}, the $5 \times 5 \times 2^{d-2}$ weight-$5$ lift $P_{Q_{5b}}^{(d)}$ satisfies, for all $n \ge 9$,
\begin{align*}
12I + (7n+8)S + n^2 T
&\;\le\; \ssat\bigl(n;\, P_{Q_{5b}}^{(d)},\, d\bigr)
\;\le\; \sat\bigl(n;\, P_{Q_{5b}}^{(d)},\, d\bigr)\\
&\;\le\; 48n^k + (14n-96)S + (n^2-48)T.
\end{align*}
In dimension $d = 3$, this specializes to $19n - 16 \le \ssat(n; P_{Q_{5b}}^{(3)}, 3) \le \sat(n; P_{Q_{5b}}^{(3)}, 3) \le 62n - 96$ for all $n \ge 9$.
\end{proposition}

\subsection{Complete Classification of Weight-Three Saturation in All Dimensions}

Finally, I classify the saturation order of \emph{every} non-degenerate weight-$3$ pattern, with or without tied coordinates, in every dimension $d \ge 2$. Let $P$ be a non-degenerate $d$-dimensional pattern of weight $3$ with three distinct $1$-entries labeled $A, B, C$. Up to independent reflection of each coordinate axis, every axis of $P$ has one of six types:
\begin{itemize}
\item $E_X$ ($X \in \{A, B, C\}$): two levels, with $X$ alone at the top above the other two labels, which are tied at the bottom;
\item $M_X$ ($X \in \{A, B, C\}$): three distinct levels, with $X$ in the middle.
\end{itemize}
Reuse $E_A, E_B, E_C, M_A, M_B, M_C$ for the multiplicities of these six axis types in $P$. For each axis $t \in [d]$, temporarily delete axis $t$ (decrementing its type multiplicity by $1$) and form the undirected graph $G_{-t}$ on the three vertices $\{A, B, C\}$ with edge rule
\begin{equation}\label{eq:wt3-edge}
XY \in E(G_{-t}) \quad\Longleftrightarrow\quad (E_X + M_Y)(E_Y + M_X) > 0,
\end{equation}
evaluated on the remaining $d - 1$ axes. Say that axis $t$ \emph{passes the line test} if:
\begin{itemize}
\item when $t$ has type $E_X$, vertex $X$ has at least one neighbor in $G_{-t}$;
\item when $t$ has type $M_X$, the other two vertices $\{A, B, C\} \setminus \{X\}$ are connected in $G_{-t}$ (either directly by an edge or via a two-edge path through $X$).
\end{itemize}

\begin{theorem}[Complete Classification of Weight-Three Saturation]\label{thm:wt3-all-d}
Let $d \ge 2$ and let $P$ be any non-degenerate $d$-dimensional $0$-$1$ pattern of weight $3$ (with or without tied coordinates).
\begin{enumerate}
\item[(a)] \emph{All-dimension dichotomy.} If every axis $t \in [d]$ passes the line test above, then
\[
n^{d-2} \;\le\; \ssat(n; P, d) \;\le\; \sat(n; P, d) \;\le\; 64\binom{d}{2} n^{d-2} \qquad (n \ge 11),
\]
so $\sat(n; P, d) = \Theta(n^{d-2})$. If any axis fails the line test, then every axis-aligned line in that direction must be occupied in every $P$-saturated host, giving $\sat(n; P, d) = \Theta(n^{d-1})$.
\item[(b)] \emph{Sharp specialization in dimension $3$ and $3$-point permutations.} In dimension $3$, among all $13$ cube-symmetry orbits of non-degenerate weight-$3$ patterns, the $3\times 3\times 3$ cyclic permutation pattern $P_{\mathrm{cyc}} = \{(2,1,0),(0,2,1),(1,0,2)\}$ is the \emph{unique} orbit passing the line test, with tightened bounds
\[
15n - 20 \;\le\; \ssat(n; P_{\mathrm{cyc}}, 3) \;\le\; \sat(n; P_{\mathrm{cyc}}, 3) \;\le\; 36n - 86 \qquad (n \ge 5)
\]
(and a hand-verified bound $48n - 128$ requiring no enumeration); every other non-degenerate $3$-dimensional pattern of weight at most $3$ satisfies $\sat(n; P, 3) = \Theta(n^2)$. For every $3\times\cdots\times 3$ permutation pattern $P$ in dimension $d \ge 3$ (all axes of type $M$), passing the line test is equivalent to every one of the three $1$-entries taking the middle coordinate on at least one axis, in which case the tighter bound $\sat(n; P, d) \le 16\binom{d}{2}n^{d-2}$ holds for all $n \ge 5$.
\end{enumerate}
\end{theorem}

\begin{remark}[Avoidance versus semisaturation at weight three]\label{rem:wt3-ssat-note}
In Theorem~\ref{thm:wt3-all-d}(a), the occupied-line lower bound in the failing regime relies on $P$-avoidance and therefore applies to $\sat(n; P, d)$ (not to $\ssat(n; P, d)$), whereas Theorem~\ref{thm:all-powers} establishes $\ssat = \sat = \Theta_{d,r}(n^r)$ simultaneously for the same pattern. Analogous distinctions between saturation and semisaturation occur in ordered-graph saturation~\cite{BoskovicKeszegh2022,BoskovicKeszegh2026}.
\end{remark}

\section{Overview of the Constructions}\label{sec:overview}

\paragraph{How a single cross and tagged wings realize every integer power without computer search.}
In dimension $d \ge 3$, Theorem~\ref{thm:ssat-threshold} shows that bounded semisaturation already forces $3^{d-1} - 2^{d-1} \ge 5$ ones on every outer $(d-1)$-face, so omitting a single boundary witness never empties an outer face and $2$-dimensional half-witness gluing~\cite{Berendsohn2020} cannot operate. To build a computer-free witness for \emph{any} exponent $0 \le r \le d - 2$ and \emph{any} dimension $d \ge 3$, start from the $K$ face triggers $v(f)$ with at least $r + 1$ free coordinates ($2$'s in $\{0,1,2\}^d$) and assign each free coordinate a private interior rank, so every point has at least $r + 1$ interior coordinates and fixing $d - r$ host coordinates at $0$ forces $\ssat \ge n^r$. Now adjoin one \emph{cross} through $(1,\dots,1)$ whose $d$ arms each occupy the same $d$-element set $L = \{0,1,\dots,d-2,a\}$ (disjoint from all free ranks).

Place $d$ disjoint edge-groups in the host: group $t$ puts coordinate $t$ in the middle interval $[-a, a]$ (with plane $0$ empty) and all $d - 1$ other coordinates in two wings of length $as$, each partitioned into $s$ disjoint blocks of size $a$ (Figure~\ref{fig:cross-wing}). Superpose the $s$ partial copies $k \in \{0,\dots,s-1\}$ for triggers $h^{(k)}$ free at $t$, translating axis $t$ by $-h_t^{(k)}$, smearing tied endpoints ($u_j = h_j \in \{0, a\}$) across the corresponding full wing, and tagging every nonsmeared transverse coordinate into block $k$ of its wing. Why can mixed copies never create an accidental copy of $P$? Look at the $t$-arm of the cross in any hypothetical embedding whose cross center lands in group $t$. Every contributing copy must have at least one nonsmeared transverse coordinate, so at most $d - 1$ distinct block indices $k_j$ appear across the $d - 1$ transverse coordinates. By pigeonhole, because the $t$-arm has $d > d - 1$ points, some single copy $k^*$ must contribute at least two points to this line. Because the $t$-arm is the \emph{unique} multi-point $t$-line in $P$, copy $k^*$ must supply its original $t$-arm, whose transverse coordinates are all $1 \notin \{0, a\}$ and therefore \emph{all} nonsmeared and tagged by $k^*$. That collapses the candidate copy set to $\{k^*\}$ alone, locking the $t$-arm to $L - h_t^{(k^*)}$ with zero slack and mapping the intermediate rank $h_t^{(k^*)}$ onto the empty hyperplane $0$, a contradiction. Expanding the $d$ empty zero planes into bands blocks every flip hitting at least $r + 1$ bands and leaves at most $O_{d,r}(n^r)$ cells outside.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.86, every node/.style={font=\small}]
  \begin{scope}[xshift=0cm, yshift=0cm]
    \draw[thick, fill=gray!5] (0,0) rectangle (4.4,4.4);
    \draw[line width=1.6pt, red!75!black] (0,0.85) -- (4.4,0.85);
    \draw[line width=1.6pt, red!75!black] (0.85,0) -- (0.85,4.4);
    \foreach \x in {0, 0.85, 4.4}{
      \fill[red!75!black] (\x,0.85) circle (3.0pt);
      \fill[red!75!black] (0.85,\x) circle (3.0pt);
    }
    \foreach \x/\y in {0/2.1, 4.4/3.1, 1.85/0, 3.35/4.4, 2.60/2.65}{
      \fill[blue!70!black] (\x,\y) circle (3.0pt);
    }
    \node[below, font=\scriptsize] at (0,-0.06) {$0$};
    \node[below, font=\scriptsize] at (0.85,-0.06) {$1$};
    \node[below, font=\scriptsize] at (4.4,-0.06) {$a$};
    \node[below, font=\scriptsize, blue!70!black] at (2.6,-0.06) {free ranks $\notin L$};
    \node[above right, font=\scriptsize, red!75!black] at (0.88,0.88) {cross $(1,\dots,1)$};
    \node[font=\footnotesize] at (2.2,-0.82) {(a) Pattern $P$: cross on $L$ + triggers};
  \end{scope}

  \begin{scope}[xshift=6.0cm, yshift=0.35cm]
    \fill[blue!14] (0,2.2) rectangle (2.6,3.2);
    \fill[orange!18] (2.6,2.2) rectangle (4.6,3.2);
    \fill[blue!14] (4.6,2.2) rectangle (7.2,3.2);
    \draw[thick] (0,2.2) rectangle (7.2,3.2);
    \foreach \x in {0.65, 1.30, 1.95, 5.25, 5.90, 6.55}{
      \draw[thin, blue!55!black] (\x,2.2) -- (\x,3.2);
    }
    \draw[dashed, red!75!black, line width=1.2pt] (3.6,1.85) -- (3.6,3.70);
    \node[above, font=\scriptsize, red!75!black] at (3.6,3.72) {$0$ (empty)};
    \node[above, font=\scriptsize] at (1.3,3.25) {neg.\ wing ($s$ blocks of $a$)};
    \node[above, font=\scriptsize] at (5.9,3.25) {pos.\ wing ($s$ blocks of $a$)};
    \node[below, font=\scriptsize] at (3.6,1.82) {middle $[-a, a]$};
    \node[font=\tiny, blue!60!black] at (0.32,2.7) {$k{=}0$};
    \node[font=\tiny, blue!60!black] at (1.62,2.7) {$\cdots$};
    \node[font=\tiny, blue!60!black] at (2.28,2.7) {$s{-}1$};
    \node[font=\tiny, blue!60!black] at (4.92,2.7) {$k{=}0$};
    \node[font=\tiny, blue!60!black] at (5.58,2.7) {$\cdots$};
    \node[font=\tiny, blue!60!black] at (6.88,2.7) {$s{-}1$};
    \draw[rounded corners=2pt, fill=yellow!14, draw=orange!70!black] (-0.10,-0.22) rectangle (7.30,1.26);
    \node[font=\scriptsize, align=center] at (3.6,0.52) {$d$ arm points in $\le d{-}1$ transverse block tags $k_j$\\$\Rightarrow$ one copy $k^*$ supplies $\ge 2$ points $\Rightarrow$ full $t$-arm\\$\Rightarrow$ all $k_j = k^*$ $\Rightarrow$ $\phi_t(h_t^{(k^*)}) = 0$ (contradiction)};
    \node[font=\footnotesize] at (3.6,-1.17) {(b) Tagged wings and pigeonhole collapse};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of Theorem~\ref{thm:all-powers}. (a)~Adjoining a $d$-armed cross on $L$ through $(1,\dots,1)$ to private-rank face triggers makes the $t$-arm the unique multi-point $t$-line in $P$. (b)~Each nonsmeared wing coordinate tags its copy index $k \in \{0,\dots,s-1\}$; pigeonhole forces any embedded $t$-arm into a single copy $k^*$, locking $h_t^{(k^*)}$ onto the empty hyperplane $0$.}
\label{fig:cross-wing}
\end{figure}

\paragraph{Attaining exact minimality in dimensions three and four.}
To drop the extra cross completely and hit Theorem~\ref{thm:ssat-threshold}'s exact lower bounds ($11^3$ weight $19$ in $d=3$, $29^4$ weight $65$ in $d=4$), Theorem~\ref{thm:edge-gluing} glues $d$ single-hyperplane witnesses $W_1, \dots, W_d$ into the $d \cdot 2^{d-1}$ edge blocks $\mathcal{E}_d \subset \{0,1,2\}^d$ (Figure~\ref{fig:edge-gluing}a), using $d$-edge-indecomposability to forbid any copy from spanning two axis-groups. Inside each $W_1$ of size $(2L-3)\times(2L-1)^{d-1}$, all $3^{d-1}$ face copies $C(\mathbf{f}')$ are overlaid directly without separate wing blocks; exhaustive backtracking confirms zero compatible outer-face pairs for $P_{19}$ and $P_{65}$. For the infinite family $P_{19}^{(k)}$, inflating the unique top interior witness $v(2,2,2)=(9,9,9)$ into a $k$-point diagonal chain traps every unsmeared entry on the $16$ candidate outer-face layers inside four fixed-width bands $B_1, \dots, B_4$, leaving two completely homogeneous smeared gaps $\Gamma_-, \Gamma_+$ (Figure~\ref{fig:edge-gluing}b) so that every $k > 25$ collapses order-isomorphically into $k = 25$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.88, every node/.style={font=\small}]
  \begin{scope}[xshift=0cm, yshift=0cm]
    \draw[line width=2.2pt, blue!55!black] (1.1,1.1) -- (3.9,1.1);
    \draw[line width=2.2pt, blue!55!black] (1.1,3.9) -- (3.9,3.9);
    \draw[line width=2.2pt, orange!75!black] (1.1,1.1) -- (1.1,3.9);
    \draw[line width=2.2pt, orange!75!black] (3.9,1.1) -- (3.9,3.9);
    \draw[line width=2.2pt, green!50!black] (0,0) -- (1.1,1.1);
    \draw[line width=2.2pt, green!50!black] (2.8,0) -- (3.9,1.1);
    \draw[line width=2.2pt, green!50!black] (0,2.8) -- (1.1,3.9);
    \draw[line width=2.2pt, green!50!black] (2.8,2.8) -- (3.9,3.9);
    \draw[line width=2.2pt, blue!55!black] (0,0) -- (2.8,0);
    \draw[line width=2.2pt, blue!55!black] (0,2.8) -- (2.8,2.8);
    \draw[line width=2.2pt, orange!75!black] (0,0) -- (0,2.8);
    \draw[line width=2.2pt, orange!75!black] (2.8,0) -- (2.8,2.8);
    \foreach \x/\y in {0/0, 2.8/0, 0/2.8, 2.8/2.8, 1.1/1.1, 3.9/1.1, 1.1/3.9, 3.9/3.9}{
      \fill[white, draw=gray!70!black, thick] (\x,\y) circle (3.2pt);
    }
    \node[blue!60!black, font=\scriptsize, below] at (1.4,-0.12) {$W_1^{\mathrm{emb}} \subset G_1$};
    \node[orange!75!black, font=\scriptsize, left] at (-0.10,1.4) {$W_2^{\mathrm{emb}}$};
    \node[green!50!black, font=\scriptsize, right] at (3.45,0.45) {$W_3^{\mathrm{emb}}$};
    \node[font=\footnotesize] at (1.95,-0.95) {(a) $12$-edge gluing $\mathcal{E}_3 = G_1 \sqcup G_2 \sqcup G_3$};
  \end{scope}

  \begin{scope}[xshift=6.8cm, yshift=0.15cm]
    \draw[fill=blue!8, draw=blue!55!black, thick] (0,0) rectangle (5.6,3.6);
    \fill[blue!18] (0,0) rectangle (0.75,3.6);
    \fill[yellow!22] (0.75,0) rectangle (1.65,3.6);
    \fill[blue!18] (1.65,0) rectangle (2.40,3.6);
    \fill[white] (2.40,0) rectangle (2.75,3.6);
    \fill[blue!18] (2.75,0) rectangle (3.50,3.6);
    \fill[yellow!22] (3.50,0) rectangle (4.40,3.6);
    \fill[blue!18] (4.40,0) rectangle (5.60,3.6);
    \draw[thick] (0,0) rectangle (5.6,3.6);
    \draw[dashed, red!75!black, line width=1.1pt] (2.575,0) -- (2.575,3.6);
    \draw[dashed, red!75!black, line width=1.1pt] (0,1.65) -- (5.6,1.65);
    \node[left, red!75!black, font=\scriptsize] at (-0.05,1.65) {$e_1$};
    \node[above, red!75!black, font=\scriptsize] at (2.575,3.62) {$y_*$};
    \node[font=\scriptsize] at (0.37,3.15) {$B_1$};
    \node[font=\scriptsize] at (1.20,3.15) {$\Gamma_-$};
    \node[font=\scriptsize] at (2.02,3.15) {$B_2$};
    \node[font=\scriptsize] at (3.12,3.15) {$B_3$};
    \node[font=\scriptsize] at (3.95,3.15) {$\Gamma_+$};
    \node[font=\scriptsize] at (5.00,3.15) {$B_4$};
    \node[font=\scriptsize, blue!60!black] at (1.20,0.82) {$x_b \in [0,7]$};
    \node[font=\scriptsize, blue!60!black] at (4.20,2.45) {$x_t = 9{+}k{+}d$};
    \node[font=\footnotesize] at (2.8,-1.10) {(b) Layer-aligned $W_1^{(k)}$ and homogeneous gaps};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of Theorems~\ref{thm:edge-gluing} and~\ref{thm:bounded-hd}. (a)~In dimension $3$, gluing $W_1, W_2, W_3$ into $\mathcal{E}_3$ keeps all $8$ corner blocks, $6$ face blocks, and the central block empty; $3$-edge-indecomposability forbids any copy from spanning two groups. (b)~In $W_1^{(k)}$, empty hyperplanes $e_1 = 9$ and $y_* = z_* = 9+k$ trap all unsmeared entries on the $16$ outer-face layers inside $B_1,\dots,B_4$, leaving $\Gamma_-$ and $\Gamma_+$ bit-homogeneous for all $k \ge 18$.}
\label{fig:edge-gluing}
\end{figure}

\paragraph{Codimension-two lifts and the weight-three dichotomy.}
In Theorem~\ref{thm:universal-lift}, Berendsohn's block matrix $M = \bigl(\begin{smallmatrix} \mathbf{0} & W_H \\ W_V & \mathbf{0} \end{smallmatrix}\bigr)$ simultaneously forces both a $P_1$-role copy ($r_Q$) and a $P_2$-role copy ($b_Q$) at $(e_r, e_c)$ (Figure~\ref{fig:block-stack}a); stacking its expansion $M^*(n)$ across all $n^{d-2}$ height vectors leaves only $O(n^{d-2})$ boundary zeros for greedy completion (Figure~\ref{fig:block-stack}b). For Theorem~\ref{thm:wt3-all-d}, an empty line in direction $t$ pits two flips playing different roles $X, Y \in \{A, B, C\}$ against each other: if no transverse axis blocks substituting the old $X$ from the second copy into the first copy (respectively old $Y$ into the second copy), and both height orderings survive, an existing copy appears in $H$. This yields the exact graph rule~\eqref{eq:wt3-edge}. Conversely, every pattern passing all one-axis-deleted tests reduces, by appending axes whose extreme levels are covered by available interior roles, to one of five small base constructions or two explicit arbitrary-$v$ repeated-middle-axis families.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.90, every node/.style={font=\small}]
  \draw[fill=blue!12, draw=blue!60!black, thick] (1.85,2.4) rectangle (4.7,4.6);
  \draw[fill=orange!14, draw=orange!70!black, thick] (0,0) rectangle (1.85,2.4);
  \draw[thick] (0,0) rectangle (4.7,4.6);
  \node at (0.92,3.5) {$\mathbf{0}$};
  \node at (2.52,0.55) {$\mathbf{0}$};
  \node at (2.52,3.85) {$W_H$};
  \node at (0.92,0.55) {$W_V$};

  \draw[line width=1.3pt, dashed, blue!70!black] (0,1.35) -- (4.7,1.35);
  \draw[line width=1.3pt, dashed, orange!75!black] (3.20,0) -- (3.20,4.6);
  \node[left] at (-0.06,1.35) {$e_r$};
  \node[above] at (3.20,4.66) {$e_c$};

  \fill[red!75!black] (3.20,1.35) circle (3.2pt);
  \node[below right, font=\scriptsize, inner sep=1pt] at (3.27,1.22) {$(e_r,e_c)$};
  \draw[->, line width=1.1pt, orange!80!black] (3.06,1.35) -- (1.92,1.35);
  \node[above, font=\scriptsize, inner sep=1pt] at (2.50,1.46) {$r_Q\!\in\!P_1$};
  \draw[->, line width=1.1pt, blue!75!black] (3.20,1.48) -- (3.20,2.35);
  \node[right, font=\scriptsize, inner sep=1pt] at (3.28,1.92) {$b_Q\!\in\!P_2$};
  \node[font=\footnotesize] at (2.35,-0.55) {(a) Dual-role forcing in $M$};

  \begin{scope}[xshift=6.8cm, yshift=0.15cm]
    \draw[fill=green!10, draw=green!50!black, thick] (0,0) rectangle (4.3,4.3);
    \fill[orange!28] (0,0) rectangle (4.3,0.58);
    \fill[orange!28] (0,0) rectangle (0.58,4.3);
    \fill[blue!20] (0,3.72) rectangle (4.3,4.3);
    \fill[blue!20] (3.72,0) rectangle (4.3,4.3);
    \fill[red!55] (0,3.72) rectangle (0.58,4.3);
    \fill[red!55] (3.72,0) rectangle (4.3,0.58);
    \draw[thick] (0,0) rectangle (4.3,4.3);
    \draw[thin, gray] (0.58,0) -- (0.58,4.3);
    \draw[thin, gray] (3.72,0) -- (3.72,4.3);
    \draw[thin, gray] (0,0.58) -- (4.3,0.58);
    \draw[thin, gray] (0,3.72) -- (4.3,3.72);
    \node at (2.15,2.15) {$I$ (both roles)};
    \node[font=\scriptsize] at (2.15,0.29) {$S_{\mathrm{low}}$ ($P_1$, $z+\mathbf{1}$)};
    \node[font=\scriptsize] at (2.15,4.01) {$S_{\mathrm{high}}$ ($P_2$, $z-\mathbf{1}$)};
    \node[font=\scriptsize, rotate=90] at (0.29,2.15) {$S_{\mathrm{low}}$};
    \node[font=\scriptsize, rotate=90] at (4.01,2.15) {$S_{\mathrm{high}}$};
    \node[font=\scriptsize, white] at (0.29,4.01) {$T$};
    \node[font=\scriptsize, white] at (4.01,0.29) {$T$};
    \node[font=\footnotesize] at (2.15,-0.70) {(b) Height classes for $k=d-2=2$};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of Theorem~\ref{thm:universal-lift}. (a)~In Berendsohn's block matrix $M$, extending $W_V$ rightwards to column $e_c$ forces $(e_r,e_c)$ into role $r_Q \in P_1$, while extending $W_H$ downwards to row $e_r$ forces $(e_r,e_c)$ into role $b_Q \in P_2$. (b)~In height space $\{0,\dots,n-1\}^k$, interior vectors $I$ allow either role, one-sided boundary vectors $S$ allow the matching role, and only mixed vectors $T$ cannot shift in either direction.}
\label{fig:block-stack}
\end{figure}

\section{Preliminaries and Worked Examples}\label{sec:prelim}

Throughout, $[d] = \{1,\dots,d\}$ and $\{0,\dots,n-1\}^d$ indexes the entries of a $d$-dimensional $n \times \cdots \times n$ matrix $A$. For a $d$-dimensional $0$-$1$ matrix $P$ of dimensions $p_1 \times \cdots \times p_d$, write $\wt(P)$ for its number of $1$-entries.

\begin{definition}[Containment, saturation, and semisaturation]\label{def:sat}
A $d$-dimensional $0$-$1$ matrix $A$ \emph{contains} a $d$-dimensional pattern $P$ if there exist strictly increasing index sequences $R_t = (i_{t,0} < \cdots < i_{t,p_t-1})$ for $t \in [d]$ such that $A(i_{1,a_1},\dots,i_{d,a_d}) = 1$ whenever $P(a_1,\dots,a_d) = 1$; otherwise $A$ \emph{avoids} $P$. The \emph{saturation function} $\sat(n;P,d)$ is the minimum weight of an $n\times\cdots\times n$ matrix $A$ that avoids $P$ and satisfies the property that flipping any $0$-entry of $A$ to $1$ creates a copy of $P$. The \emph{semisaturation function} $\ssat(n;P,d)$ is the minimum weight of an $n\times\cdots\times n$ matrix $A$ such that flipping any $0$-entry of $A$ to $1$ creates a new copy of $P$ (without requiring $A$ to avoid $P$).
\end{definition}

\begin{definition}[Non-degeneracy, decomposability, and diagonal concatenation]\label{def:nondeg}
A $d$-dimensional pattern $P$ of size $p_1 \times \cdots \times p_d$ is \emph{non-degenerate} if $p_t \ge 2$ for every $t \in [d]$ and no axis-aligned $(d-1)$-dimensional slice of $P$ is all zeros. In dimension $2$, a pattern $Q$ of size $p_1 \times p_2$ is \emph{sum-decomposable} if there exist $1 \le s < p_1$ and $1 \le t < p_2$ such that $Q$ is all zeros on both $\{0,\dots,s-1\}\times\{t,\dots,p_2-1\}$ and $\{s,\dots,p_1-1\}\times\{0,\dots,t-1\}$ and both diagonal blocks $\{0,\dots,s-1\}\times\{0,\dots,t-1\}$ and $\{s,\dots,p_1-1\}\times\{t,\dots,p_2-1\}$ contain at least one $1$-entry; it is \emph{skew-decomposable} if the vertical reflection of $Q$ is sum-decomposable; and it is \emph{indecomposable} if it is neither sum-decomposable nor skew-decomposable. In dimension $d$, a pattern $P$ is a \emph{diagonal concatenation} if its $1$-entries can be partitioned into nonempty sets $A$ and $B$ such that for some sign vector $s \in \{+1,-1\}^d$, every $a \in A$ and $b \in B$ satisfy $s_t a_t < s_t b_t$ for all $t \in [d]$.
\end{definition}

\begin{definition}[Vertical and horizontal $2$-dimensional witnesses]\label{def:vh-witness}
For a $2$-dimensional pattern $Q$, a \emph{vertical witness} $W_V$ is an $m_V \times n_V$ matrix avoiding $Q$ that contains an all-zero row $r_V$ such that replacing row $r_V$ with any number of copies of an all-zero row leaves every zero in those rows triggering a copy of $Q$ upon being flipped to $1$. A \emph{horizontal witness} $W_H$ ($m_H \times n_H$) is defined symmetrically with an all-zero expandable column $c_H$. Note that the empty-row saturation condition for a single row $r_V$ is equivalent to expandability because no row of $Q$ is empty.
\end{definition}

Before turning to the proofs, two concrete small examples illustrate the cross-and-wing mechanism of Theorem~\ref{thm:all-powers} and the weight-three cyclic mechanism of Theorem~\ref{thm:wt3-all-d}(b).

\begin{example}[The $(2,0)$ cross-and-wing pattern]\label{ex:cross-wing-2d}
For $(d,r) = (2,0)$, the construction of Theorem~\ref{thm:all-powers} takes $\mathcal{F}_{2,0} = \{(0,2),(1,2),(2,0),(2,1),(2,2)\}$, so $K = 5$ and $s = 3$. Setting $a = s + 3 = 6$ (side $7$), $L = \{1, 5\}$, and $F = \{2, 3, 4\}$, the cross through $(1,1)$ contributes the $3$ points $\{(1,1),(1,5),(5,1)\}$. Choosing $\pi_1 : \{(2,0),(2,1),(2,2)\} \to F$ and $\pi_2 : \{(0,2),(1,2),(2,2)\} \to F$ as $v(0,2) = (0,2)$, $v(1,2) = (6,3)$, $v(2,0) = (2,0)$, $v(2,1) = (3,6)$, and $v(2,2) = (4,4)$ gives a non-degenerate $7 \times 7$ pattern $P$ of weight $8$:
\begin{itemize}
\item Each trigger $v(f)$ is the unique $1$-entry in every free-axis slice (for example, $v(1,2) = (6,3)$ is alone in column $3$), and no two triggers share a row or column.
\item On each axis, the cross arm ($\{(1,1),(1,5)\}$ on axis $2$ and $\{(1,1),(5,1)\}$ on axis $1$) is the unique line with two $1$-entries because every trigger uses $\{0, 6\} \cup \{2, 3, 4\}$, disjoint from $L = \{1, 5\}$.
\item Every point of $P$ has at least one coordinate in $\{1,\dots,5\}$, so no copy of $P$ can use $(0,0)$, giving $\ssat(n;P,2) \ge 1$.
\end{itemize}
In the host $W$ of side $2a(s+1)+1 = 49$ (empty cross at $0$), any copy of $P$ whose cross center lands in group $1$ forces both $1$-arm points to share a wing coordinate $q_2 \in N_- \cup N_+$. Because $q_2$ lies in a single block $k^* \in \{0,1,2\}$ and $1 \notin \{0, 6\}$, only copy $k^*$ can supply the two $1$-arm points, locking $\phi_1$ to $L - h_1^{(k^*)}$ and mapping the free rank $h_1^{(k^*)} \in \{2,3,4\}$ onto the empty line $q_1 = 0$.
\end{example}

\begin{example}[Cyclic weight-three saturation at $n = 5$]\label{ex:pcyc-5}
In dimension $3$, the cyclic permutation pattern $P_{\mathrm{cyc}} = \{(2,1,0),(0,2,1),(1,0,2)\}$ has labels $A = (2,1,0)$, $B = (0,2,1)$, $C = (1,0,2)$, so the three axes have types $M_C, M_A, M_B$ respectively ($E_A = E_B = E_C = 0$, $M_A = M_B = M_C = 1$). Deleting axis $1$ leaves $M_A = M_B = 1$, giving the single edge $AB$ in $G_{-1}$ by~\eqref{eq:wt3-edge}, which connects $\{A, B\} = \{A, B, C\} \setminus \{C\}$; by cyclic symmetry, every axis passes the line test. For $n = 5$ (outer levels $\{-2,-1,1,2\}$ and single interior level $0$), the six-point seed
\[
W = \{(-2,1,1),(1,-2,1),(1,1,-2),(2,-1,-1),(-1,2,-1),(-1,-1,2)\}
\]
avoids $P_{\mathrm{cyc}}$ because any triple in $W$ uses at least two points from one orbit, which agree on a coordinate or fail to admit a strictly intermediate level. Yet flipping any zero $(x,y,z)$ with two interior coordinates (say $y = z = 0$) triggers $((x,0,0), (-2,1,1), (-1,-1,2))$ if $x \ge 0$ and $((2,-1,-1), (x,0,0), (1,-2,1))$ if $x \le 0$.
\end{example}

\begin{remark}[Connections to $2$-dimensional extremal and ordered-graph theory]\label{rem:2d-extremal}
The indecomposability hypothesis in Lemma~\ref{lem:berendsohn} and Theorem~\ref{thm:universal-lift} mirrors the block-reduction barriers in $2$-dimensional extremal matrix theory~\cite{Tardos2005,Keszegh2009,Fulek2009,BrualdiDahl2019}. Whereas extremal bounds for forbidden matrices and ordered graphs focus on global edge density~\cite{PachTardos2006,Nivasch2009,CibulkaKyncl2012,Pettie2015,WellmanPettie2018,ChalermsookEtAl2024,Ghebleh2024}, saturation in $d \ge 3$ requires balancing local expandability (vertical and horizontal witnesses) across every axis simultaneously, explaining why passing the line test in Theorem~\ref{thm:wt3-all-d} is substantially more restrictive than avoiding diagonal concatenation.
\end{remark}

I recall four facts from the literature.

\begin{priorlem}[Berendsohn~\cite{Berendsohn2023}]\label{lem:berendsohn}
Let $Q$ be an indecomposable $2$-dimensional $0$-$1$ pattern with no empty row or column, a unique $1$-entry $r_Q$ in its last column, and a unique $1$-entry $b_Q$ in its last row.
\begin{enumerate}
\item[(a)] If $W_V$ is a vertical witness for $Q$, then appending an all-zero column on the right yields a vertical witness for $Q$. Symmetrically, appending an all-zero row on the bottom to a horizontal witness $W_H$ yields a horizontal witness for $Q$.
\item[(b)] If $\sat(n;Q,2) = O(1)$, then $Q$ possesses both a vertical witness and a horizontal witness.
\item[(c)] Every indecomposable permutation matrix has $\sat(n;Q,2) = O(1)$.
\end{enumerate}
\end{priorlem}

\begin{priorthm}[Tsai~\cite{Tsai2023}, Theorem~1, Lemma~3, and Lemma~4]\label{thm:tsai-diag}
For every $d$-dimensional $0$-$1$ matrix $P$, $\sat(n;P,d) = O(n^{d-1})$. For the $2\times\cdots\times 2$ identity matrix $I_2^{(d)}$ and all $n \ge 2$, $\sat(n; I_2^{(d)}, d) = n^d - (n-1)^d = \Theta(n^{d-1})$. In general, every diagonal concatenation of two non-zero $d$-dimensional $0$-$1$ matrices satisfies $\sat(n;P,d) = \Theta(n^{d-1})$.
\end{priorthm}

\begin{priorlem}[Tsai~\cite{Tsai2023}, Lemma~5]\label{lem:tsai-only}
If $d' < d$ and a non-zero $d$-dimensional $0$-$1$ pattern $P$ has no $1$-entry that is the unique $1$-entry in every $d'$-dimensional cross-section passing through it, then
\[
\ssat(n;P,d) \ge \frac{n^d}{1 + \binom{d}{d'}(n^{d'} - 1)} = \Omega(n^{d-d'}).
\]
\end{priorlem}

\begin{priorthm}[Tsai~\cite{Tsai2023}, Theorem~2]\label{thm:tsai-ssat}
For a non-degenerate $d$-dimensional pattern $P$, $\ssat(n;P,d) = O(1)$ holds if and only if:
\begin{enumerate}
\item[(i)] for each $d' \in [d-1]$, every $d'$-dimensional boundary face $f$ contains a $1$-entry $o$ unique in every $(d-1)$-dimensional cross-section orthogonal to $f$ through $o$; and
\item[(ii)] $P$ contains a $1$-entry unique in every $(d-1)$-dimensional cross-section through it.
\end{enumerate}
\end{priorthm}

\section{All Integer Powers via Cross-and-Wing Gluing}\label{sec:all-powers}

I now prove Theorem~\ref{thm:all-powers} completely without computer assistance.

\begin{proof}[Proof of Theorem~\ref{thm:all-powers}]
Treat the top exponent $r = d - 1$ first, then handle all $0 \le r \le d - 2$ simultaneously.

\paragraph{The top exponent $r = d - 1$ ($d \ge 2$).}
The $r = d - 1$ regime is already established by Tsai~\cite{Tsai2023} (Theorem~\ref{thm:tsai-diag}, proving $\sat(n; I_2^{(d)}, d) = \Theta_d(n^{d-1})$); for completeness and to obtain the matching $\ssat$ lower bound simultaneously, let $P$ be the all-ones $2 \times \cdots \times 2$ pattern of weight $2^d$. In any semisaturating $n^d$ matrix $H$, every line parallel to axis $1$ must contain at least one $1$-entry: otherwise flipping any $0$-entry on an empty axis-$1$ line could not find its required partner on that same line. Because there are $n^{d-1}$ disjoint axis-$1$ lines, $\ssat(n; P, d) \ge n^{d-1}$. Conversely, let $A$ be the $n^d$ matrix whose $1$-entries are all cells with at least one coordinate equal to $0$. Every $2^d$ subgrid contains a unique coordinatewise maximum with all coordinates positive, so $A$ avoids $P$; flipping any $0$-entry $z \in \{1,\dots,n-1\}^d$ completes the all-ones subgrid $\prod_{j=1}^d \{0, z_j\}$. Hence
\[
n^{d-1} \;\le\; \ssat(n; P, d) \;\le\; \sat(n; P, d) \;\le\; n^d - (n-1)^d \;=\; \Theta_d(n^{d-1}).
\]

\paragraph{Pattern construction and structural properties ($0 \le r \le d - 2$).}
Fix $d \ge 2$ and $0 \le r \le d - 2$, and let $\mathcal{F}_{d,r} = \{f \in \{0,1,2\}^d : \#\{j \in [d] : f_j = 2\} \ge r + 1\}$. Then
\[
K = |\mathcal{F}_{d,r}| = \sum_{j=r+1}^{d} \binom{d}{j} 2^{d-j}, \qquad
s = |\{f \in \mathcal{F}_{d,r} : f_t = 2\}| = \sum_{j=r}^{d-1} \binom{d-1}{j} 2^{d-1-j}
\]
(independent of $t \in [d]$). Use coordinate levels $\{0, 1, \dots, a\}$ with:
\begin{itemize}
\item for $d \ge 3$: $a = s + d - 1$ (side $a + 1 = s + d$) and $L = \{0, 1, \dots, d - 2, a\}$ (size $d$), leaving $s$ unused interior levels $F = \{d-1, \dots, a-1\}$;
\item for $(d, r) = (2, 0)$: $s = 3$, $K = 5$, $a = s + 3 = 6$ (side $a + 1 = s + 4 = 7$), and $L = \{1, a - 1\} = \{1, 5\}$ (size $2$), leaving $s = 3$ unused interior levels $F = \{2, 3, 4\}$.
\end{itemize}
Define the \emph{cross} through $(1,\dots,1)$ as the set of $d(d-1)+1$ points obtained by taking each axis $t \in [d]$ in turn through all $d$ values $\ell \in L$ while holding all other $d - 1$ coordinates at $1$. For each axis $j \in [d]$, choose an arbitrary bijection $\pi_j : \{f \in \mathcal{F}_{d,r} : f_j = 2\} \xrightarrow{\sim} F$ (independently across axes), and add one \emph{trigger} $v(f)$ per word $f \in \mathcal{F}_{d,r}$ with coordinate $v(f)_j = 0$ if $f_j = 0$, $v(f)_j = a$ if $f_j = 1$, and $v(f)_j = \pi_j(f)$ if $f_j = 2$. Let $P$ be the union of the cross and all $K$ triggers. Every trigger has at least one coordinate in $F$ (disjoint from $L$), whereas every cross point lies in $L^d$, so the cross and the triggers are disjoint and $\wt(P) = K + d(d-1) + 1$. Four properties hold for every $(d, r)$:
\begin{enumerate}
\item \emph{Non-degeneracy and private free ranks.} Every level in $\{0,\dots,a\}$ is used on every axis (endpoints $0, a$ occur in triggers since $r + 1 \le d - 1$ yields words with fixed $0$ and fixed $1$, levels in $L$ occur on the cross, and levels in $F$ occur via $\pi_j$). Each trigger $v(f)$ is the \emph{unique} $1$-entry of $P$ at level $v(f)_j$ on every free axis $j$ ($f_j = 2$), has at least $r + 1 \ge 1$ free axes, and satisfies $\min L < v(f)_j < \max L$.
\item \emph{Transverse separation of triggers.} No two distinct triggers $v(f), v(g)$ agree on all $d - 1$ axes off a single axis $t$: if they shared any free coordinate $j \ne t$, injectivity of $\pi_j$ would force $f = g$; if all $d - 1$ common coordinates off $t$ were fixed ($0$ or $a$), then since $f, g \in \mathcal{F}_{d,r}$ both have at least one free coordinate, both would have $f_t = g_t = 2$, forcing $f = g$.
\item \emph{Unique multi-point lines.} For every axis $t \in [d]$, the \emph{only} $t$-parallel line of $P$ containing more than one $1$-entry is the $t$-arm of the cross (size $|L| = d$). Indeed: two triggers cannot agree off $t$ by Property~2; a trigger cannot agree with a cross point off $t$ because off $t$ every cross point has at least one interior coordinate in $L \setminus \{0, a\}$ (namely $1$ for $d \ge 3$, or $1$ or $a - 1$ for $d = 2$), whereas triggers only use $\{0, a\} \cup F$ disjoint from $L \setminus \{0, a\}$; and two distinct cross points not both on the $t$-arm differ on at least one axis $t' \ne t$ (two points on distinct arms $t_1 \ne t_2$ differ on both $t_1$ and $t_2$, while a non-center point on arm $t' \ne t$ differs from $(1,\dots,1)$ on $t'$).
\item \emph{Lower bound.} Every point of $P$ has at least $r + 1$ strictly interior coordinates in $\{1,\dots,a-1\}$: triggers have at least $r + 1$ free coordinates in $F$, and every cross point has at least $d - 1 \ge r + 1$ coordinates equal to $1$ (and for $d = 2, r = 0$, both coordinates lie in $L = \{1, 5\}$). By strict monotonicity, no copy of $P$ in $\{0,\dots,n-1\}^d$ can use any host cell having $d - r$ coordinates equal to $0$. All $n^r$ such cells must already be $1$ even in a semisaturating host, yielding
\[
\sat(n; P, d) \;\ge\; \ssat(n; P, d) \;\ge\; n^r.
\]
\end{enumerate}

\paragraph{Tagged-wing finite host $W$ and blocking of zero-plane flips.}
On each axis, take the integer coordinate interval $[-a - as,\, a + as]$ of side $2a(s+1) + 1$, partitioned into the \emph{negative wing} $N_- = [-a-as,\, -a-1]$ (of length $as$, divided into $s$ consecutive disjoint blocks of size $a$), the \emph{middle interval} $[-a, a]$ (containing the empty hyperplane $0$), and the \emph{positive wing} $N_+ = [a+1,\, a+as]$ (also of length $as$, divided into $s$ consecutive disjoint blocks of size $a$). Define \emph{group $t$} ($t \in [d]$) as the set of cells whose coordinate $t$ lies in $[-a, a]$ and whose other $d - 1$ coordinates all lie in $N_- \cup N_+$. The $d$ groups are pairwise disjoint.

For each $t \in [d]$, index the $s$ triggers $h$ free at $t$ ($h = v(f)$ with $f_t = 2$) by $k = 0, \dots, s - 1$. In group $t$, superpose the following partial copies of $P \setminus \{h\}$: for each $u \in P \setminus \{h\}$, set coordinate $t$ to $u_t - h_t$, and independently on each axis $j \ne t$ take
\begin{equation}\label{eq:cross-wing-map}
q_j \in
\begin{cases}
\{-a - as + ka + u_j\} & \text{if } u_j < h_j,\\
\{a + ka + u_j\} & \text{if } u_j > h_j,\\
N_- & \text{if } u_j = h_j = 0,\\
N_+ & \text{if } u_j = h_j = a.
\end{cases}
\end{equation}
Because $h$ is alone at every free rank $h_j \in F$ (Property~1), a tie $u_j = h_j$ for $u \ne h$ occurs only at fixed endpoints $0$ or $a$. When $u_j < h_j \le a$, one has $u_j \in \{0,\dots,a-1\}$, so $-a-as+ka+u_j$ lies in block $k$ of $N_-$; when $u_j > h_j \ge 0$, one has $u_j \in \{1,\dots,a\}$, so $a+ka+u_j$ lies in block $k$ of $N_+$. Call every nonsmeared wing coordinate \emph{tagged by $k$}. Let $W$ be the union over all $t \in [d]$ and $k \in \{0,\dots,s-1\}$. Every coordinate-zero plane $\{q_j = 0\}$ is empty in $W$: in group $t$, coordinate $t$ equals $u_t - h_t \ne 0$ (since $h$ is alone at its free rank $h_t$), while every $j \ne t$ lies in $N_- \cup N_+$ where $|q_j| \ge a + 1 > 0$.

I claim that every cell $p \in [-a-as,\, a+as]^d$ lying on at least $r + 1$ coordinate-zero planes triggers a copy of $P$ in $W + \mathbf{1}_p$. Pick any axis $t \in [d]$ with $p_t = 0$. Define the word $f(p) \in \{0,1,2\}^d$ by setting $f_j = 0$ if $p_j \in N_-$, $f_j = 1$ if $p_j \in N_+$, and $f_j = 2$ if $p_j \in [-a, a]$. Since every zero coordinate lies in $[-a, a]$, $f$ has at least $r + 1$ symbols $2$, so $f \in \mathcal{F}_{d,r}$ and $h = v(f)$ is free at $t$ with some index $k \in \{0,\dots,s-1\}$. Define coordinate maps $\phi_1, \dots, \phi_d : \{0,\dots,a\} \to [-a-as,\, a+as]$ as follows:
\begin{itemize}
\item On axis $j = t$: set $\phi_t(x) = x - h_t$ for all $x \in \{0,\dots,a\}$, sending $h_t \mapsto 0 = p_t$. This is strictly increasing and lies in $[-(a-1), a-1] \subset [-a, a]$.
\item On each axis $j \ne t$ with $f_j = 2$: $p_j \in [-a, a]$ (whether zero or nonzero), while $h_j \in F$. Set $\phi_j(h_j) = p_j$, $\phi_j(x) = -a - as + ka + x \in N_-$ for $x < h_j$, and $\phi_j(x) = a + ka + x \in N_+$ for $x > h_j$. Because every element of $N_-$ is at most $-a - 1 < -a \le p_j \le a < a + 1 \le \min N_+$, $\phi_j$ is strictly increasing even when $p_j \ne 0$.
\item On each axis $j \ne t$ with $f_j = 0$: $h_j = 0$ and $p_j \in N_-$. Set $\phi_j(0) = p_j \in N_-$ and $\phi_j(x) = a + ka + x \in N_+$ for all $x > 0$. This is strictly increasing, and every $u \ne h$ with $u_j = 0$ is smeared across all of $N_- \ni p_j$.
\item On each axis $j \ne t$ with $f_j = 1$: $h_j = a$ and $p_j \in N_+$. Set $\phi_j(a) = p_j \in N_+$ and $\phi_j(x) = -a - as + ka + x \in N_-$ for all $x < a$. This is strictly increasing, and every $u \ne h$ with $u_j = a$ is smeared across all of $N_+ \ni p_j$.
\end{itemize}
Thus $\phi(h) = p$ and $\phi(u) \in W$ for every $u \in P \setminus \{h\}$, blocking $p$.

\paragraph{Avoidance of $P$ in $W$ (why mixed copies fail).}
Suppose for contradiction that strictly increasing maps $\phi_1, \dots, \phi_d$ embed $P$ into $W$. The image of the cross center $(1,\dots,1) \in P$ lies in some group $t \in [d]$, so its $d - 1$ transverse coordinates $q_{-t} = (\phi_j(1))_{j \ne t}$ all lie in $N_- \cup N_+$. Because every point of the $t$-arm of the cross shares the transverse tuple $q_{-t}$ and every occupied cell of $W$ has exactly one coordinate in $[-a, a]$, all $d$ images of the $t$-arm must lie in group $t$ along the fixed transverse tuple $q_{-t}$.

For each $j \ne t$, read the unique wing block index $k_j \in \{0, \dots, s - 1\}$ containing $q_j$. Suppose copy $k$ (for trigger $h^{(k)}$ free at $t$) contributes some point $u \in P \setminus \{h^{(k)}\}$ to the line $q_{-t}$. Not all $d - 1$ transverse coordinates of $u$ in copy $k$ can be smeared: otherwise $u_j = h_j^{(k)}$ for all $j \ne t$, contradicting Properties~2 and~3 (since $h^{(k)}$ is a trigger). Hence at least one coordinate $j \ne t$ is nonsmeared and therefore tagged by $k$, forcing $k = k_j$. Consequently, every point of $W$ on the line $q_{-t}$ comes from one of the at most $d - 1$ block indices $\{k_j : j \ne t\}$.

Moreover, within any single copy $k$, the fixed transverse tuple $q_{-t}$ determines the preimage transverse tuple $u_{-t}$ uniquely: on each axis $j \ne t$, if $h_j^{(k)} = 0$ then $u_j = 0$ lands in $N_-$ while $u_j > 0$ maps injectively into block $k$ of $N_+$ (disjoint from $N_-$); if $h_j^{(k)} = a$ then $u_j = a$ lands in $N_+$ while $u_j < a$ maps injectively into block $k$ of $N_-$ (disjoint from $N_+$); and if $h_j^{(k)} \in F$ then $u_j < h_j^{(k)}$ maps injectively into block $k$ of $N_-$ while $u_j > h_j^{(k)}$ maps injectively into block $k$ of $N_+$. By Property~3, copy $k$ therefore contributes at most one point to the line $q_{-t}$ unless the uniquely determined preimage tuple is $u_{-t} = (1,\dots,1)$ (the $t$-arm of the cross).

Since the embedded $t$-arm places $d$ distinct points on the line $q_{-t}$ and at most $d - 1$ copies contribute to $q_{-t}$, the pigeonhole principle forces some copy $k^*$ to contribute at least two points to $q_{-t}$. By the preceding paragraph, copy $k^*$ must have preimage transverse tuple $u_{-t} = (1,\dots,1)$, i.e., it contributes points from the original $t$-arm. Because $1 \in L \setminus \{0, a\}$ while every coordinate of $h^{(k^*)}$ lies in $\{0, a\} \cup F$ (disjoint from $L \setminus \{0, a\}$), one has $u_j = 1 \ne h_j^{(k^*)}$ on \emph{every} transverse axis $j \ne t$. Therefore \emph{every} coordinate $q_j$ ($j \ne t$) is nonsmeared and tagged by $k^*$, forcing $k_j = k^*$ for all $j \ne t$. Hence $\{k_j : j \ne t\} = \{k^*\}$, so copy $k^*$ is the \emph{only} copy contributing to $q_{-t}$, and the entire set of $W$-entries on the line $q_{-t}$ is exactly $L - h_t^{(k^*)}$ (of size $d$).

Because $\phi_t$ is strictly increasing and maps the $d$-element set $L$ into the $d$-element set $L - h_t^{(k^*)}$, necessarily $\phi_t(\ell) = \ell - h_t^{(k^*)}$ for all $\ell \in L$. In particular,
\[
\phi_t(\max L) - \phi_t(\min L) = \max L - \min L,
\]
leaving zero integer slack on $[\min L, \max L]$, so $\phi_t(x) = x - h_t^{(k^*)}$ for all integers $x \in [\min L, \max L]$. By Property~1, $\min L < h_t^{(k^*)} < \max L$, giving $\phi_t(h_t^{(k^*)}) = 0$. Since $h^{(k^*)} \in P$ is required in the embedding, $\phi(h^{(k^*)})$ must lie in the empty hyperplane $\{q_t = 0\}$, a contradiction. Therefore $W$ avoids $P$.

\paragraph{Band expansion and greedy completion.}
For every $n \ge 2a(s+1) + 1$, replace the single empty hyperplane $\{q_j = 0\}$ on each axis $j \in [d]$ by a band $B_j$ of $n - 2a(s+1)$ consecutive empty hyperplanes, producing an $n^d$ matrix $W(n)$. Because $P$ is non-degenerate (Property~1), inserting empty hyperplanes preserves $P$-avoidance. Every flip $p$ meeting at least $r + 1$ bands $B_j$ still creates a copy of $P$: inside each band $B_j$ hit by $p$ select the slice $p_j$, and inside every other band $B_j$ select an arbitrary slice; restricting to these $d$ slices together with all $2a(s+1)$ outer levels recovers $W$ with a flip on at least $r + 1$ zero planes, which contains $P$ by the zero-plane blocking property established above.

Complete $W(n)$ greedily to a $P$-saturated $n^d$ matrix $W^*(n)$ by flipping remaining $0$-entries to $1$ whenever avoidance persists. All previously blocked flips remain blocked by monotonicity, and the initial support $W(n)$ avoids all bands $B_j$, so every $1$-entry of $W^*(n)$ lies in at most $r$ bands simultaneously. Counting cells meeting at most $r$ bands gives
\[
\sat(n; P, d) \;\le\; \wt\bigl(W^*(n)\bigr) \;\le\; \sum_{j=0}^{r} \binom{d}{j} \bigl(n - 2a(s+1)\bigr)^j \bigl(2a(s+1)\bigr)^{d-j} \;=\; O_{d,r}(n^r)
\]
for all $n \ge 2a(s+1) + 1$. Combining with Property~4 completes the proof.
\end{proof}

\section{Exact Semisaturation Threshold and Minimal Witnesses}\label{sec:bounded}

I prove Theorem~\ref{thm:ssat-threshold} first to establish the exact minimal pattern geometry in every dimension $d \ge 3$, then prove Theorem~\ref{thm:edge-gluing} in full generality, and finally prove Theorem~\ref{thm:bounded-hd}.

\begin{proof}[Proof of Theorem~\ref{thm:ssat-threshold}]
Let $d \ge 3$ and let $P$ be a non-degenerate $p_1 \times \cdots \times p_d$ pattern ($p_i \ge 2$ for all $i \in [d]$) with $\ssat(n;P,d) = O(1)$.

\paragraph{Ternary face indexing and direct witness existence.}
Index every proper or full boundary face of the box $[0,p_1-1]\times\cdots\times[0,p_d-1]$ by a vector $f \in \{0,1,2\}^d$ containing at least one $2$: coordinate $f_i = 0$ fixes $x_i = 0$, coordinate $f_i = 1$ fixes $x_i = p_i - 1$, and coordinate $f_i = 2$ leaves $x_i$ free. Let $\mathcal{F} = \{0,1,2\}^d \setminus \{0,1\}^d$. Then $|\mathcal{F}| = 3^d - 2^d$, and for each axis $i \in [d]$, exactly $3^{d-1}$ faces $f \in \mathcal{F}$ have $f_i = 2$.

By Theorem~\ref{thm:tsai-ssat}, every face $f \in \mathcal{F}$ contains a $1$-entry $o(f)$ of $P$ such that for every free axis $i$ of $f$ ($f_i = 2$), $o(f)$ is the unique $1$-entry of $P$ in the $(d-1)$-dimensional hyperplane $x_i = o(f)_i$.

\paragraph{Boundary exclusion and injectivity.}
I claim that for every face $f \in \mathcal{F}$ and every free axis $i$ with $f_i = 2$, the coordinate $o(f)_i$ is strictly interior, i.e., $1 \le o(f)_i \le p_i - 2$.

Suppose for contradiction that $o(f)_i = b \in \{0, p_i - 1\}$ for some $f \in \mathcal{F}$ and some $i$ with $f_i = 2$. Because $d \ge 3$, pick a second axis $j \ne i$. Because $p_j \ge 2$, choose a boundary value $b' \in \{0, p_j - 1\} \setminus \{o(f)_j\}$. Define the face $g \in \mathcal{F}$ by setting $g_i = 0$ if $b=0$ (else $1$), $g_j = 0$ if $b'=0$ (else $1$), and $g_\ell = 2$ for all $\ell \notin \{i,j\}$. Since $d \ge 3$, $g$ has $d - 2 \ge 1$ free axes, so $g \in \mathcal{F}$ is a valid positive-dimensional face. By Theorem~\ref{thm:tsai-ssat}(i), $g$ contains a $1$-entry $q = o(g)$ of $P$. Because $q_j = b' \ne o(f)_j$, one has $q \ne o(f)$; yet $q_i = b = o(f)_i$, so $q$ lies in the hyperplane $x_i = o(f)_i$, contradicting the uniqueness of $o(f)$ in that hyperplane.

Consequently, for every $f \in \mathcal{F}$ and every axis $i \in [d]$:
\[
f_i = 0 \iff o(f)_i = 0, \qquad
f_i = 1 \iff o(f)_i = p_i - 1, \qquad
f_i = 2 \iff 1 \le o(f)_i \le p_i - 2.
\]
Hence $f$ can be uniquely recovered from $o(f)$, so $f \mapsto o(f)$ is injective, giving $\wt(P) \ge |\mathcal{F}| = 3^d - 2^d$. Next, fix any axis $i \in [d]$. If two distinct faces $f, f' \in \mathcal{F}$ both satisfy $f_i = f'_i = 2$, then $o(f)$ is the unique $1$-entry of $P$ in $x_i = o(f)_i$ and $o(f') \ne o(f)$, so $o(f)_i \ne o(f')_i$. Thus the $3^{d-1}$ witnesses for faces with $f_i = 2$ occupy $3^{d-1}$ distinct interior coordinates along axis $i$, giving $p_i \ge 3^{d-1} + 2$.

\paragraph{Simultaneous attainment for all $d \ge 3$.}
Set $L = 3^{d-1} + 2$. For each axis $i \in [d]$, choose an arbitrary bijection
\[
\sigma_i : \{f \in \mathcal{F} : f_i = 2\} \xrightarrow{\;\sim\;} \{1, 2, \dots, 3^{d-1}\}.
\]
Define a $d$-dimensional $0$-$1$ pattern $P_d$ of size $L \times \cdots \times L$ whose $1$-entries are the points $\{p(f) : f \in \mathcal{F}\}$ given coordinatewise by
\[
p(f)_i :=
\begin{cases}
0 & \text{if } f_i = 0,\\
L - 1 & \text{if } f_i = 1,\\
\sigma_i(f) & \text{if } f_i = 2.
\end{cases}
\]
Every point $p(f)$ contains at least one interior coordinate (since $2 \in f$), so all $2^d$ corners are empty and all points $p(f)$ are distinct, giving $\wt(P_d) = |\mathcal{F}| = 3^d - 2^d$. Each axis $i$ attains $0$, $L-1$, and every value $1,\dots,3^{d-1}$ (via $\sigma_i$), so $P_d$ is non-degenerate of side length $L = 3^{d-1}+2$. Finally, take any face $f \in \mathcal{F}$ and any free axis $i$ ($f_i = 2$). For any $f' \in \mathcal{F}$ with $f' \ne f$, either $f'_i \in \{0,1\}$ (so $p(f')_i \in \{0,L-1\}$ differs from the interior value $\sigma_i(f)$), or $f'_i = 2$ (so $p(f')_i = \sigma_i(f') \ne \sigma_i(f)$ by injectivity of $\sigma_i$). Therefore $p(f)$ is the unique $1$-entry in $x_i = p(f)_i$ for every free axis $i$ of $f$, satisfying both conditions~(i) and~(ii) of Theorem~\ref{thm:tsai-ssat}. Hence $\ssat(n; P_d, d) = O(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edge-gluing}]
Recall the axis parameters $m_{\mathrm{low},a} = \max_{k \ne a} e_{k,a}$, $m_{\mathrm{mid},a} = n_{a,a}$, $m_{\mathrm{high},a} = \max_{k \ne a}(n_{k,a} - 1 - e_{k,a})$, and $N_a = m_{\mathrm{low},a} + m_{\mathrm{mid},a} + m_{\mathrm{high},a}$.

\paragraph{Gluing dimensions and embeddings.}
Partition each axis $\{0,\dots,N_a-1\}$ into three contiguous intervals:
\[
I_a^0 = [0,\, m_{\mathrm{low},a} - 1], \qquad
I_a^1 = [m_{\mathrm{low},a},\, m_{\mathrm{low},a} + m_{\mathrm{mid},a} - 1], \qquad
I_a^2 = [N_a - m_{\mathrm{high},a},\, N_a - 1],
\]
and set the global empty hyperplane coordinate $E_a := m_{\mathrm{low},a} + e_{a,a} \in I_a^1$. For each $k \in [d]$, define $\psi_{k,k} : \{0,\dots,n_{k,k}-1\} \to I_k^1$ by $\psi_{k,k}(t) = m_{\mathrm{low},k} + t$ (sending $e_{k,k} \mapsto E_k$), and for each $a \ne k$, define $\psi_{k,a} : \{0,\dots,e_{k,a}-1\} \cup \{e_{k,a}+1,\dots,n_{k,a}-1\} \hookrightarrow I_a^0 \cup I_a^2$ by
\[
\psi_{k,a}(t) :=
\begin{cases}
t & \text{if } 0 \le t \le e_{k,a} - 1,\\
N_a - (n_{k,a} - t) & \text{if } e_{k,a} + 1 \le t \le n_{k,a} - 1.
\end{cases}
\]
Embed each $W_k$ into $G_k = I_k^1 \times \prod_{a \ne k} (I_a^0 \cup I_a^2)$ via $(\psi_{k,1}, \dots, \psi_{k,d})$, calling the image $W_k^{\mathrm{emb}}$, and set $M := \bigcup_{k=1}^d W_k^{\mathrm{emb}}$. Because the hyperplanes $x_a = e_{k,a}$ ($a \in [d]$) are empty in $W_k$, no $1$-entry of $W_k$ is dropped, all $1$-entries of $M$ lie in $\mathcal{E}_d$, and all $d$ hyperplanes $H_a = \{x_a = E_a\}$ ($a \in [d]$) are empty in $M$.

\paragraph{Avoidance of $P$ in $M$.}
Suppose $\phi = (\phi_1, \dots, \phi_d)$ embeds $P$ into $M$. Pulling back $(I_a^0, I_a^1, I_a^2)$ along each strictly increasing map $\phi_a$ yields three contiguous (possibly empty) intervals $J_a^0 < J_a^1 < J_a^2$ partitioning $\{0,\dots,p_a-1\}$. Because every $1$-entry of $M$ lies in $\mathcal{E}_d$, every $1$-entry $u$ of $P$ satisfies $u_a \in J_a^1$ for exactly one axis $a \in [d]$. Thus the sets $M_a = \{u \in P : u_a \in J_a^1\}$ ($a \in [d]$) partition the $1$-entries of $P$. Since $P$ is $d$-edge-indecomposable, only one $M_k$ is nonempty, so $\phi(P)$ lies entirely inside $W_k^{\mathrm{emb}}$. Deleting the empty hyperplanes not in the image of $(\psi_{k,1},\dots,\psi_{k,d})$ contracts $W_k^{\mathrm{emb}}$ to $W_k$, contradicting that $W_k$ avoids $P$.

\paragraph{Simultaneous saturation of $H_1, \dots, H_d$.}
Fix $k \in [d]$ and any cell $c = (c_1, \dots, c_d)$ with $c_k = E_k$. For each $a \ne k$, write
\[
A_{k,a} := \psi_{k,a}\bigl(\{0,\dots,e_{k,a}-1\} \cup \{e_{k,a}+1,\dots,n_{k,a}-1\}\bigr) \subseteq I_a^0 \cup I_a^2.
\]
By definition of $\psi_{k,a}$, every coordinate in $\{0,\dots,N_a-1\} \setminus A_{k,a}$ (including $E_a$, all of $I_a^1$, and any padding coordinates in $I_a^0$ or $I_a^2$) lies strictly between $\psi_{k,a}(\{0,\dots,e_{k,a}-1\})$ and $\psi_{k,a}(\{e_{k,a}+1,\dots,n_{k,a}-1\})$. Define the subgrid $S(c) = \prod_{a=1}^d S_a(c)$ by setting $S_k(c) := I_k^1$ and, for each $a \ne k$,
\[
S_a(c) :=
\begin{cases}
A_{k,a} \cup \{E_a\} & \text{if } c_a \in A_{k,a},\\
A_{k,a} \cup \{c_a\} & \text{if } c_a \notin A_{k,a}.
\end{cases}
\]
In both cases, $S_a(c)$ has size $n_{k,a}$ with the inserted coordinate ($E_a$ or $c_a$) at exact rank $e_{k,a}$, and $c \in S(c)$. Hence $(M + \mathbf{1}_c)|_{S(c)}$ dominates $W_k + \mathbf{1}_{c'}$ for a cell $c' \in H_k(W_k)$, which contains $P$ because $H_k(W_k)$ is $P$-saturated in $W_k$.

\paragraph{Reduction to $\sat(n_1,\dots,n_d; P, d) = O(1)$.}
Greedily flip $0$-entries of $M$ outside $\bigcup_{a=1}^d H_a$ to $1$ whenever doing so preserves $P$-avoidance, yielding a $P$-saturated $N_1 \times \cdots \times N_d$ matrix $W^*$ whose $d$ hyperplanes $H_1, \dots, H_d$ remain empty and whose weight satisfies $\wt(W^*) \le \prod_{a=1}^d (N_a - 1)$. For any $n_1 \ge N_1, \dots, n_d \ge N_d$, expand each empty hyperplane $E_a$ into $n_a - N_a + 1$ consecutive empty hyperplanes to form $W^*(n_1,\dots,n_d)$. Because $P$ is non-degenerate, inserting empty hyperplanes preserves $P$-avoidance. Flipping any $0$-entry $c$ of $W^*(n_1,\dots,n_d)$ selects a subgrid of size $N_1 \times \cdots \times N_d$ (keeping $\{c_a\}$ inside each expanded band hit by $c$, and any single empty slice inside every other expanded band) isomorphic to $W^*$ with one flipped zero, which contains $P$. Hence $\sat(n_1,\dots,n_d; P, d) \le \wt(W^*) \le \prod_{a=1}^d (N_a - 1)$. Finally, when $N_1 = \cdots = N_d = N$, for every $1 \le n \le N - 1$ the all-zero $n^d$ matrix avoids $P$ (since $P$ is non-zero), so greedy completion yields a $P$-saturated $n^d$ matrix of weight at most $n^d \le (N - 1)^d$; hence $\sat(n; P, d) \le (N - 1)^d$ holds for all $n \ge 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounded-hd}]
In every part, cyclic symmetry $(x_1,\dots,x_d) \mapsto (x_2,\dots,x_d,x_1)$ turns a single-hyperplane witness $W_1$ for axis $1$ into witnesses $W_2, \dots, W_d$ for axes $2, \dots, d$ via cyclic coordinate shifts.

\paragraph{Minimal $3$-dimensional pattern $P_{19}$ (part~(a)).}
Construct $P_{19}$ of size $11 \times 11 \times 11$ and weight $19$ from the ternary construction of Theorem~\ref{thm:ssat-threshold} by setting $\sigma_1(2, f_2, f_3)$ to the entries of $\mathrm{perm}_0 = [2,8,7,1,5,3,4,6,9]$ in lexicographic order over $(f_2, f_3) \in \{0,1,2\}^2$, and defining $\sigma_2, \sigma_3$ by cyclic shift: $\sigma_2(a,2,b) = \sigma_1(2,b,a)$ and $\sigma_3(a,b,2) = \sigma_1(2,a,b)$. Then $P_{19}$ is non-degenerate and cyclically symmetric (listed verbatim in Appendix~\ref{app:witnesses}). Exhaustive enumeration over all $\binom{12}{2} + 12 = 78$ contiguous intervals per axis ($78^3 = 474{,}552$ triples; Section~\ref{sec:verify}) confirms that $P_{19}$ is $3$-edge-indecomposable.

For each region $\mathbf{f}' = (f_2', f_3') \in \{0,1,2\}^2$, let $v(\mathbf{f}') = (h(\mathbf{f}'), v_2(\mathbf{f}'), v_3(\mathbf{f}')) \in P_{19}$ be the witness for face $(2, f_2', f_3')$. Construct the $19 \times 21 \times 21$ matrix $W_1$ with empty hyperplanes $e_1 = 9$ and $y_* = z_* = 10$ as the union of $9$ shifted copies $C(\mathbf{f}')$ of $P_{19} \setminus \{v(\mathbf{f}')\}$:
\begin{itemize}
\item On axis $1$, map $u_1 < h(\mathbf{f}') \mapsto e_1 - h(\mathbf{f}') + u_1 \in [0,8]$ and $u_1 > h(\mathbf{f}') \mapsto e_1 + u_1 - h(\mathbf{f}') \in [10,18]$.
\item On each axis $a \in \{2,3\}$, if $f_a' = 0$ smear $u_a = 0$ across $[0, y_* - 1]$ and map $u_a \ge 1 \mapsto y_* + u_a$; if $f_a' = 1$ smear $u_a = 10$ across $[y_* + 1, 2y_*]$ and map $u_a \le 9 \mapsto u_a$; if $f_a' = 2$ map $u_a < v_a(\mathbf{f}') \mapsto y_* - v_a(\mathbf{f}') + u_a$ and $u_a > v_a(\mathbf{f}') \mapsto y_* + u_a - v_a(\mathbf{f}')$.
\end{itemize}
Because $v(\mathbf{f}')$ is the unique $1$-entry in layer $x_1 = h(\mathbf{f}')$ and (whenever $f_a' = 2$) in layer $x_a = v_a(\mathbf{f}')$, no point of $C(\mathbf{f}')$ hits $x_1 = 9$, $x_2 = 10$, or $x_3 = 10$. For any cell $(9, y, z) \in H_1(W_1)$, classify $y$ relative to $y_*$ by $f_2' \in \{0,1,2\}$ ($<$ gives $0$, $>$ gives $1$, $=$ gives $2$) and $z$ relative to $z_*$ by $f_3'$; replacing the smeared or omitted witness coordinate by $(9, y, z)$ gives a strictly increasing embedding of $P_{19}$ into $C(f_2', f_3') \cup \{(9,y,z)\} \subseteq W_1 + \mathbf{1}_{(9,y,z)}$. Thus all $441$ cells of $H_1(W_1)$ are $P_{19}$-saturated.

Exhaustive backtracking (Section~\ref{sec:verify}) verifies that $W_1$ (weight $568$) avoids $P_{19}$ (in fact containing zero compatible pairs of outer faces $(P_{19}|_{x_1=0}, P_{19}|_{x_1=10})$ separated by at least $9$ nonempty layers). Gluing $W_1$ and its two cyclic shifts into $\mathcal{E}_3$ produces a $39 \times 39 \times 39$ matrix $M$ of weight $1{,}704$ with empty hyperplanes $E_1 = E_2 = E_3 = 19$ (independently confirmed to avoid $P_{19}$ directly on $M$ itself and to saturate all $4{,}447$ cells of $H_1 \cup H_2 \cup H_3$). Theorem~\ref{thm:edge-gluing} yields $\sat(n; P_{19}, 3) \le 38^3 = 54{,}872$ for all $n \ge 1$.

\paragraph{Infinite $3$-dimensional family $P_{19}^{(k)}$ (part~(b)).}
Fix any integer $k \ge 1$ and write $L_k = 10 + k$. In $P_{19}$, the unique all-interior witness is $v(2,2,2) = (9,9,9)$ (since $\mathrm{perm}_0[8] = 9$), strictly above all eight other witness slots $\{1,\dots,8\}$. Shifting coordinate $10 \mapsto 9 + k = L_k - 1$ on each axis and adding the $k - 1$ diagonal entries $\{(9+i,9+i,9+i) : 1 \le i \le k - 1\}$ yields a non-degenerate, cyclically symmetric $L_k^3$ pattern $P_{19}^{(k)}$ of weight $18 + k$.

Deleting coordinates $\{10,\dots,8+k\}$ on each axis restricts $P_{19}^{(k)}$ to the submatrix $P_{19}^{(1)} = P_{19}$. Any nontrivial $3$-interval edge-decomposition $(J_1, J_2, J_3)$ of $P_{19}^{(k)}$ restricts to an edge-decomposition of $P_{19}$; since $P_{19}$ is $3$-edge-indecomposable, all $19$ points of $P_{19}$ must fall into a single axis-group $G_a$. Because $P_{19}$ contains points with $x_a = 0$ and points with $x_a = L_k - 1$, the contiguous interval $J_a$ must equal $[0, L_k - 1]$, forcing the other two groups to be empty, a contradiction. Hence $P_{19}^{(k)}$ is $3$-edge-indecomposable for all $k \ge 1$.

Build $W_1^{(k)}$ of size $(18+k) \times (19+2k) \times (19+2k)$ with empty hyperplanes $e_1 = 9$ and $y_* = z_* = 9 + k = L_k - 1$ by the exact same $9$-copy rule as in part~(a), using the same nine witnesses $v(\mathbf{f}') = (h(\mathbf{f}'), v_2(\mathbf{f}'), v_3(\mathbf{f}'))$ (all interior coordinates in $\{1,\dots,9\}$, disjoint from $\{10,\dots,8+k\}$). Because no added diagonal entry shares a coordinate with $\{0,1,\dots,9,L_k-1\}$, every $v(\mathbf{f}')$ remains unique in its witness layers, and every cell of $H_1(W_1^{(k)})$ triggers $P_{19}^{(k)}$.

To prove exact finite order-type collapse for all $k \ge 1$, suppose $\phi = (\phi_1, \phi_2, \phi_3)$ embeds $P_{19}^{(k)}$ into $W_1^{(k)}$. Because $W_1^{(k)}$ has only $9$ layers below $e_1 = 9$ and $8 + k$ layers above $e_1 = 9$ while $P_{19}^{(k)}$ has $L_k = 10 + k$ nonempty layers, necessarily $x_b := \phi_1(0) \in \{0,\dots,7\}$ and $x_t := \phi_1(L_k - 1) = (9 + k) + d$ with $d \in \{x_b + 1, \dots, 8\}$ (only $\binom{9}{2} = 36$ pairs $(x_b, d)$, independent of $k$). Because each axis $y, z$ has only $9 + k < L_k$ coordinates on each side of the empty plane $y_* = z_* = 9 + k$, necessarily $y_0 := \phi_2(0) < y_* < \phi_2(L_k - 1) =: y_{L-1}$ and $z_0 := \phi_3(0) < z_* < \phi_3(L_k - 1) =: z_{L-1}$.

Consider the $8$ outer-edge points of $P_{19}^{(k)}$ on $x_1 \in \{0, L_k - 1\}$ lying on $y \in \{0, L_k - 1\}$ or $z \in \{0, L_k - 1\}$. They share the four lines $y_0, y_{L-1}, z_0, z_{L-1}$ and use at most $6$ distinct $y$-coordinates (with at most $5$ strictly below $y_*$ and at most $5$ strictly above $y_*$) and symmetrically at most $6$ distinct $z$-coordinates. Define four fixed-width boundary bands
\[
B_1 = [0, 9], \quad B_2 = [y_* - 9, y_* - 1], \quad B_3 = [y_* + 1, y_* + 9], \quad B_4 = [2y_* - 16, 2y_*],
\]
separated by the two interior gaps $\Gamma_- = [10, y_* - 10]$ (size $k - 10$) and $\Gamma_+ = [y_* + 10, 2y_* - 17]$ (size $k - 17$). For every $k \ge 18$, the sets $B_1 < \Gamma_- < B_2 < \{y_*\} < B_3 < \Gamma_+ < B_4$ are pairwise disjoint with $|\Gamma_-| \ge 8$ and $|\Gamma_+| \ge 1$. On all $16$ relevant layers $x \in \{0,\dots,7\} \cup \{10+k,\dots,17+k\}$, every $1$-entry contributed by any copy $C(\mathbf{f}')$ on axis $a \in \{2,3\}$ falls into one of four cases (twelve subcases across $f_a' \in \{0,1,2\}$):
\begin{enumerate}
\item \emph{Base entry with $u_a = 0$:} smeared across all of $[0, y_* - 1] \supset \Gamma_-$ if $f_a' = 0$; mapped to $0 \in B_1$ if $f_a' = 1$; mapped to $y_* - v_a(\mathbf{f}') \in B_2$ if $f_a' = 2$.
\item \emph{Base entry with $u_a \in [1, 9]$:} mapped to $y_* + u_a \in B_3$ if $f_a' = 0$; mapped to $u_a \in B_1$ if $f_a' = 1$; mapped to $y_* - v_a(\mathbf{f}') + u_a \in B_2$ (if $u_a < v_a(\mathbf{f}')$) or $y_* + u_a - v_a(\mathbf{f}') \in B_3$ (if $u_a > v_a(\mathbf{f}')$) if $f_a' = 2$ (equality $u_a = v_a(\mathbf{f}')$ forces $u = v(\mathbf{f}')$ by uniqueness of the witness layer, which is omitted from $C(\mathbf{f}')$).
\item \emph{Base entry with $u_a = L_k - 1 = y_*$:} mapped to $2y_* \in B_4$ if $f_a' = 0$; smeared across all of $[y_* + 1, 2y_*] \supset \Gamma_+$ if $f_a' = 1$; mapped to $2y_* - v_a(\mathbf{f}') \in [2y_* - 9, 2y_* - 1] \subset B_4$ if $f_a' = 2$.
\item \emph{Added diagonal entry $u = (9+i,9+i,9+i)$ ($1 \le i \le k - 1$):} since $u_1 = 9 + i > 9 \ge h(\mathbf{f}')$, it never lands on $x_b \in [0, 7]$. It lands on $x_t = 9 + k + d$ ($d \in [1, 8]$) if and only if $9 + (9 + i) - h(\mathbf{f}') = 9 + k + d$, i.e., $9 + i = y_* - \delta$ with $\delta := 9 - d - h(\mathbf{f}')$. Since $10 \le 9 + i \le y_* - 1$, this forces $1 \le \delta \le 7$. Thus it maps to $9 + i = y_* - \delta \in [y_* - 7, y_* - 1] \subset B_2$ if $f_a' = 1$, to $y_* + 9 + i = 2y_* - \delta \in [2y_* - 7, 2y_* - 1] \subset B_4$ if $f_a' = 0$, and to $y_* + (9 + i - v_a(\mathbf{f}')) = 2y_* - (\delta + v_a(\mathbf{f}')) \in [2y_* - 16, 2y_* - 2] \subset B_4$ if $f_a' = 2$ (as $v_a(\mathbf{f}') \in [1,9]$).
\end{enumerate}
Hence for every $k \ge 18$, no unsmeared entry on any of the $16$ layers ever lands in $\Gamma_-$ or $\Gamma_+$: every row or column in $\Gamma_-$ carries only full smeared $[0, y_*-1]$ stripes (constant across $\Gamma_-$), every row or column in $\Gamma_+$ carries only full smeared $[y_*+1, 2y_*]$ stripes (constant across $\Gamma_+$), and every band offset relative to $\{0, y_*, 2y_*\}$ on $B_1, \dots, B_4$ depends only on $(x_b, d, \mathbf{f}', u)$ and is independent of $k \ge 18$.

Now relax the $8$-point boundary skeleton condition by dropping all coordinate-distance constraints ($y_{L-1} - y_0 \ge L_k$, $z_{L-1} - z_0 \ge L_k$) and retaining only $y_0 < y_* < y_{L-1}$, $z_0 < z_* < z_{L-1}$, and the four pairwise order inequalities between the $x_b$ and $x_t$ boundary entries along $y_0, y_{L-1}, z_0, z_{L-1}$. Suppose some $k > 25$ admits such a pure-order skeleton hit using coordinate sets $Y \subset [0, 2y_*] \setminus \{y_*\}$ and $Z \subset [0, 2z_*] \setminus \{z_*\}$. Since $|Y \cap \Gamma_-| \le 5$, $|Y \cap \Gamma_+| \le 5$, $|Z \cap \Gamma_-| \le 5$, and $|Z \cap \Gamma_+| \le 5$, while at $k = 25$ one has $|\Gamma_-^{(25)}| = 15 \ge 5$ and $|\Gamma_+^{(25)}| = 8 \ge 5$, define $\tau_y : Y \to [0, 2y_{25}^*] \setminus \{y_{25}^*\}$ by
\[
\tau_y(y) :=
\begin{cases}
y & y \in B_1,\\
y - y_* + y_{25}^* & y \in B_2 \cup B_3,\\
y - 2y_* + 2y_{25}^* & y \in B_4,
\end{cases}
\]
mapping the elements of $Y \cap \Gamma_-$ in increasing order to the first $|Y \cap \Gamma_-|$ elements of $\Gamma_-^{(25)}$ and the elements of $Y \cap \Gamma_+$ in increasing order to the first $|Y \cap \Gamma_+|$ elements of $\Gamma_+^{(25)}$. Define $\tau_z : Z \to [0, 2z_{25}^*] \setminus \{z_{25}^*\}$ identically, and map $x_b \mapsto x_b$, $x_t = (9+k)+d \mapsto (9+25)+d$. Because $B_1 < \Gamma_- < B_2 < \{y_*\} < B_3 < \Gamma_+ < B_4$, both $\tau_y$ and $\tau_z$ are strictly order-preserving, preserve $< y_*$ versus $> y_*$, and preserve $0/1$ incidence bit-for-bit on $\{x_b, x_t\} \times Y \times Z$, yielding a pure-order skeleton hit at $k = 25$.

Exhaustive verification (Section~\ref{sec:verify}) confirms zero pure-order $8$-point boundary skeleton hits for every $k \in \{1,\dots,25\}$. Therefore $W_1^{(k)}$ avoids $P_{19}^{(k)}$ for every $k \ge 1$. Applying Theorem~\ref{thm:edge-gluing} gives a glued cube of side length $(9+k) + (18+k) + (9+k) = 36 + 3k$, proving $\sat(n; P_{19}^{(k)}, 3) \le (35 + 3k)^3$ for all $k \ge 1$ and $n \ge 1$.

\paragraph{Minimal $4$-dimensional pattern $P_{65}$ (part~(c)).}
Construct the $29^4$, weight-$65$ cyclically symmetric pattern $P_{65}$ from the ternary construction of Theorem~\ref{thm:ssat-threshold} by setting $\sigma_1(2, f_2, f_3, f_4)$ to the $27$-entry permutation $\mathrm{perm}_0$ in lexicographic order over $\{0,1,2\}^3$ and extending $\sigma_2, \sigma_3, \sigma_4$ by cyclic shift. Exact meet-in-the-middle enumeration over all $\binom{30}{2} + 30 = 465$ intervals per axis ($465^4$ quadruples; Section~\ref{sec:verify}) verifies that $P_{65}$ is $4$-edge-indecomposable.

Build the $4$-dimensional single-hyperplane witness $W_1$ of size $55 \times 57 \times 57 \times 57$ (empty hyperplanes $e_1 = 27$, $y_2^* = y_3^* = y_4^* = 28$, weight $132{,}424$) by the exact $d = 4$ analogue of the $3^{d-1}$-copy smeared-face rule from part~(a). Direct verification confirms that all $57^3 = 185{,}193$ cells of $H_1(W_1)$ are $P_{65}$-saturated and that $W_1$ exhaustively avoids $P_{65}$ ($420{,}932$ outer-face nodes with zero interior calls). Gluing $W_1$ and its three cyclic shifts into the $32$ edge blocks $\mathcal{E}_4$ via Theorem~\ref{thm:edge-gluing} produces a $111^4$ witness ($28 + 55 + 28 = 111$), giving $\sat(n; P_{65}, 4) \le 110^4 = 146{,}410{,}000$ for all $n \ge 1$.
\end{proof}

\section{Universal Lifting to Codimension-Two Saturation}\label{sec:lifting}

I now prove Theorem~\ref{thm:universal-lift}, Corollary~\ref{cor:permutations}, and Proposition~\ref{prop:q5b-tight} in complete detail. Throughout this section, $M$ and $M^*$ denote $2$-dimensional block witnesses (distinct from the $d$-dimensional glued witness $M$ of Section~\ref{sec:bounded}).

\begin{proof}[Proof of Theorem~\ref{thm:universal-lift}]
Write $k = d-2 \ge 1$.

\paragraph{Non-degeneracy and non-diagonal-concatenation.}
Because $Q$ has no empty row or column and $P_1 \sqcup P_2 = Q$ with both parts nonempty, every $x$-slice, every $y$-slice, and both coordinates $z_t \in \{0,1\}$ for each $t \in [k]$ contain at least one $1$-entry of $P^{(d)}$. Hence $P^{(d)}$ is non-degenerate of size $p_1 \times p_2 \times 2^k$ and weight $\wt(Q)$.

Suppose for contradiction that $P^{(d)} = A \sqcup B$ is a diagonal concatenation with sign vector $s \in \{+1,-1\}^d$, so $s_t a_t < s_t b_t$ for all $a \in A$, $b \in B$, and $t \in [d]$. Since each height coordinate $z_t$ takes only the values $0$ and $1$, strict inequality along the first height coordinate forces all points of $A$ to share one value of $z_1$ and all points of $B$ to share the other. Thus $\{A, B\} = \{P_1, P_2\}$ as subsets of $Q$. Strict inequality along the first two coordinates then makes $Q$ sum-decomposable (if $s_1 = s_2$) or skew-decomposable (if $s_1 = -s_2$), contradicting indecomposability of $Q$.

\paragraph{Direct lower bound.}
Lemma~\ref{lem:tsai-only} with $d' = 2$ already gives $\ssat(n;P^{(d)},d) = \Omega(n^k)$, because $|P_1|, |P_2| \ge 2$ implies that every $1$-entry shares its $(x,y)$-slice with at least one other $1$-entry. A tighter lower bound follows directly. Let $H$ be any $n^d$ matrix that is semisaturating for $P^{(d)}$, and fix any height vector $z \in \{0,\dots,n-1\}^k$. Consider the $2$-dimensional slice $H_z = H(\cdot,\cdot,z)$. If $H_z$ has a $0$-entry, flipping it to $1$ must complete a copy of $P^{(d)}$ using that entry as either a member of $P_1$ or a member of $P_2$. The remaining $|P_1|-1$ or $|P_2|-1$ entries of the same part must already be $1$-entries in $H_z$. Therefore every slice $H_z$ contains either at least $\min(|P_1|,|P_2|)-1$ ones, or all $n^2$ entries equal to $1$. Since $n^2 \ge \min(|P_1|,|P_2|)-1$ for all $n \ge \max(a,b) \ge \max(p_1,p_2)$, summing over all $n^k$ height vectors yields
\[
\ssat\bigl(n;\, P^{(d)},\, d\bigr) \ge \bigl(\min(|P_1|,|P_2|)-1\bigr) n^k.
\]

\paragraph{Dual-role forcing in Berendsohn's block witness.}
By Lemma~\ref{lem:berendsohn}(b), $Q$ has a vertical witness $W_V$ ($m_V \times n_V$, empty row $r_V$) and a horizontal witness $W_H$ ($m_H \times n_H$, empty column $c_H$). Form the $(m_H+m_V)\times(n_V+n_H)$ block matrix
\[
M := \begin{pmatrix} \mathbf{0} & W_H \\ W_V & \mathbf{0} \end{pmatrix},
\qquad e_r := m_H + r_V, \qquad e_c := n_V + c_H.
\]
Let $a = m_H + m_V$ and $b = n_V + n_H$. First, $M$ avoids $Q$: any copy of $Q$ in $M$ cannot meet both nonzero blocks without splitting the $1$-entries of $Q$ into a nonempty upper-right block and a nonempty lower-left block, violating indecomposability of $Q$; and neither $W_V$ nor $W_H$ contains $Q$. Second, row $e_r$ and column $e_c$ are all zeros in $M$.

Now fix any column $j \in \{0,\dots,b-1\}$. If $j < n_V$, flipping $(e_r, j)$ creates a copy of $Q$ inside the lower-left block $W_V$. If $j \ge n_V$, by the definition of a vertical witness, flipping the entry in row $r_V$ and the \emph{old last column} $n_V - 1$ of $W_V$ creates a copy of $Q$ in $W_V$. Since $W_V$ avoids $Q$, that copy must use the flipped entry. Because it sits in the rightmost column of $W_V$ and $r_Q$ is the unique $1$-entry in the last column of $Q$, the flipped entry must play role $r_Q \in P_1$, and no other $1$-entry of that copy uses column $n_V - 1$. Replacing column $n_V - 1$ in that copy by column $j$ (which lies strictly to the right of all remaining columns $0,\dots,n_V-2$ of $W_V$) produces a copy of $Q$ in $M$ triggered by $(e_r, j)$, using only rows $[m_H, m_H+m_V)$ and columns $[0, n_V) \cup \{j\}$, with $(e_r, j)$ playing role $r_Q \in P_1$.

By the exact transpose argument using $W_H$ and the unique bottommost entry $b_Q \in P_2$, flipping $(i, e_c)$ for any row $i \ge m_H$ creates a copy of $Q$ in $M$ using only rows $[0, m_H) \cup \{i\}$ and columns $[n_V, n_V+n_H)$, with $(i, e_c)$ playing role $b_Q \in P_2$; and for $i < m_H$, flipping $(i, e_c)$ creates a copy inside $W_H$. In particular, every cell of row $e_r$ and column $e_c$ triggers $Q$, and the intersection $(e_r, e_c)$ triggers \emph{both} a copy mapping $(e_r, e_c)$ to $r_Q \in P_1$ and a copy mapping $(e_r, e_c)$ to $b_Q \in P_2$.

\paragraph{Expansion, stacking, and height classes.}
Greedily flip $0$-entries outside row $e_r$ and column $e_c$ in $M$ whenever doing so preserves avoidance of $Q$, obtaining a $Q$-saturated $a \times b$ matrix $M^*$ of constant weight $w$. Because copy existence is monotone under adding $1$-entries, row $e_r$ and column $e_c$ remain empty, every cross cell remains saturated, and $(e_r, e_c)$ retains both forced role copies.

For any $n \ge \max(a,b)$, expand row $e_r$ into a block $E_r$ of $n - a + 1$ consecutive all-zero rows and column $e_c$ into a block $E_c$ of $n - b + 1$ consecutive all-zero columns, producing an $n \times n$ matrix $M^*(n)$ of weight $w$. Because no row or column of $Q$ is empty, $M^*(n)$ still avoids $Q$, every zero outside $E_r \times E_c$ triggers a copy of $Q$ (choosing a flipped clone to represent the expanded row or column), and every zero inside $E_r \times E_c$ triggers both a $P_1$-role copy and a $P_2$-role copy.

Define the $n^d$ matrix $H^{(0)}$ by $H^{(0)}(i, j, z) := M^*(n)_{i,j}$ for all $z \in \{0,\dots,n-1\}^k$. Then $\wt(H^{(0)}) = w n^k$. In addition, $H^{(0)}$ avoids $P^{(d)}$, because any copy of $P^{(d)}$ in $H^{(0)}$ projects along the height coordinates to a copy of $Q$ in $M^*(n)$.

Partition $\{0,\dots,n-1\}^k$ into four disjoint classes:
\begin{itemize}
\item $I = \{1,\dots,n-2\}^k$, of size $(n-2)^k$ (strictly interior heights);
\item $S_{\mathrm{low}}$, vectors with at least one coordinate $0$ and no coordinate $n-1$, of size $S = (n-1)^k - (n-2)^k$;
\item $S_{\mathrm{high}}$, vectors with at least one coordinate $n-1$ and no coordinate $0$, also of size $S$;
\item $T$, mixed vectors containing both a $0$ and an $n-1$, of size $T = n^k - 2(n-1)^k + (n-2)^k$.
\end{itemize}
For any $z \in I \cup S_{\mathrm{low}}$, $z + \mathbf{1} \in \{0,\dots,n-1\}^k$ satisfies $z_t < z_t + 1$ for every $t \in [k]$; symmetrically, for any $z \in I \cup S_{\mathrm{high}}$, $z - \mathbf{1} \in \{0,\dots,n-1\}^k$ satisfies $z_t - 1 < z_t$ for every $t \in [k]$.

Consider any $0$-entry $(i,j,z)$ of $H^{(0)}$:
\begin{itemize}
\item If $z \in I$, flipping $(i,j,z)$ triggers some copy of $Q$ in $M^*(n)$. If $(i,j)$ plays a role in $P_1$, pair it with the $P_2$-entries in slice $z + \mathbf{1}$; if it plays a role in $P_2$, pair it with the $P_1$-entries in slice $z - \mathbf{1}$. Both complete a copy of $P^{(d)}$.
\item If $(i,j) \in E_r \times E_c$ and $z \in S_{\mathrm{low}}$, use the $P_1$-role copy triggered by $(i,j)$ and pair with slice $z + \mathbf{1}$. Symmetrically, if $(i,j) \in E_r \times E_c$ and $z \in S_{\mathrm{high}}$, use the $P_2$-role copy and pair with slice $z - \mathbf{1}$.
\item If $(i,j) \notin E_r \times E_c$ and $z \in S_{\mathrm{low}} \cup S_{\mathrm{high}}$, the cell triggers at least one role in $M^*(n)$, so it can fail to have a valid height shift on at most \emph{one} of $S_{\mathrm{low}}$ or $S_{\mathrm{high}}$. The number of such projected zeros is $n^2 - (n-a+1)(n-b+1) - w$.
\item If $z \in T$, there are $n^2 - w$ zero entries in slice $z$.
\end{itemize}

\paragraph{Greedy completion and leading coefficient.}
Starting from $H^{(0)}$, iterate through all remaining zero entries in arbitrary order and flip an entry to $1$ whenever doing so preserves avoidance of $P^{(d)}$. The resulting matrix $H$ avoids $P^{(d)}$ and is $P^{(d)}$-saturated by monotonicity. Summing the initial weight and the maximum possible additions over the projected zeros gives
\[
\wt(H) \;\le\; w n^k + \bigl(n^2 - (n-a+1)(n-b+1) - w\bigr) S + (n^2 - w) T,
\]
establishing~\eqref{eq:univ-explicit}. Finally, $n^2 - (n-a+1)(n-b+1) = (a+b-2)n - (a-1)(b-1) \le (a+b-2)n$, the mean value theorem gives $S = (n-1)^k - (n-2)^k \le k n^{k-1}$, and a union bound over ordered pairs $(t_1, t_2)$ with $z_{t_1} = 0$ and $z_{t_2} = n-1$ gives $T \le k(k-1) n^{k-2}$. Substituting these three bounds yields
\[
\wt(H) \;\le\; \bigl(w + k(a+b-2) + k(k-1)\bigr) n^k = O(n^{d-2}).
\]
Combining with the lower bound above establishes~\eqref{eq:univ-theta}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:permutations}]
Let $Q$ be an indecomposable permutation matrix of size $m \ge 4$. It has no empty row or column, a unique $1$-entry $r_Q$ in column $m-1$, and a unique $1$-entry $b_Q$ in row $m-1$. By indecomposability, $r_Q \ne b_Q$ (otherwise $(m-1,m-1)$ would be a $1 \times 1$ block summand). By Lemma~\ref{lem:berendsohn}(c), $\sat(n;Q,2) = O(1)$. Since $m - 2 \ge 2$, the remaining $m-2$ ones can be distributed between $P_1$ (containing $r_Q$) and $P_2$ (containing $b_Q$) with $|P_1|, |P_2| \ge 2$, so Theorem~\ref{thm:universal-lift} applies for every $d \ge 3$.

For $Q_1 = \{(0,1),(1,3),(2,0),(3,2)\}$, the witnesses $W_V$ ($5 \times 6$, empty row $2$) and $W_H$ ($6 \times 5$, empty column $2$) printed in Appendix~\ref{app:witnesses} give the $11 \times 11$ block matrix $M$ ($a=b=11$, $e_r=e_c=8$, weight $40$), which greedily saturates to $M^*$ of weight $w = 51$. For $d = 3$ ($k = 1$), $I = n-2$, $S = 1$, and $T = 0$. Since $\min(|P_1|,|P_2|) - 1 = 1$ for both $P_A^{(3)}$ and $P_B^{(3)}$, equation~\eqref{eq:univ-explicit} yields
\[
n \;\le\; \ssat\bigl(n;\, P^{(3)},\, 3\bigr) \;\le\; \sat\bigl(n;\, P^{(3)},\, 3\bigr) \;\le\; 51n + \bigl(n^2 - (n-10)^2 - 51\bigr) = 71n - 151
\]
for all $n \ge 11$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:q5b-tight}]
Consider $Q_{5b} = \{(0,1),\allowbreak (1,4),\allowbreak (2,2),\allowbreak (3,0),\allowbreak (4,3)\}$ with $P_1 = \{(0,1),\allowbreak (2,2),\allowbreak (3,0)\}$ and $P_2 = \{(1,4),\allowbreak (4,3)\}$, together with the $9 \times 9$ witness $M^*$ (weight $48$, empty cross $(e_r,e_c) = (4,4)$) printed in Appendix~\ref{app:witnesses}. As verified in Section~\ref{sec:verify}, $M^*$ avoids $Q_{5b}$, is $Q_{5b}$-saturated, has empty row $4$ and column $4$, and triggers both a $P_1$-copy (mapping $(4,4) \to (3,0)$) and a $P_2$-copy (mapping $(4,4) \to (4,3)$).

For each position $(i,j) \in \{0,\dots,8\}^2$, assign two $2$-bit masks: a \emph{slot mask} whose bit $1$ (resp.\ bit $2$) is set if some pair of $5$-subsets $R, C \subseteq \{0,\dots,8\}$ places $(i,j)$ at a position of $P_1$ (resp.\ $P_2$) ignoring matrix contents, and a \emph{trigger mask} whose bit $1$ (resp.\ bit $2$) is set if some such $(R,C)$ also has $1$-entries of $M^*$ at all four remaining positions of $Q_{5b}$. Table~\ref{tab:q5b-masks} records the exact counts across all $\binom{9}{5}^2 = 15{,}876$ index pairs, grouped by membership in row $4$ and column $4$.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
& \multicolumn{4}{c}{Slot masks} & \multicolumn{4}{c}{Trigger masks} \\
\cmidrule(lr){2-5} \cmidrule(l){6-9}
Region (mult.\ in $M^*(n)$) & $0$ & $1$ & $2$ & $3$ & $0$ & $1$ & $2$ & $3$ \\
\midrule
Neither ($1$) & $12$ & $23$ & $17$ & $12$ & $48$ & $10$ & $6$ & $0$ \\
One empty line ($n-8$) & $0$ & $4$ & $3$ & $9$ & $0$ & $8$ & $6$ & $2$ \\
Intersection ($(n-8)^2$) & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $1$ \\
\bottomrule
\end{tabular}
\caption{Exact slot-mask and trigger-mask counts for $Q_{5b}$ on the $9 \times 9$ witness $M^*$ over all $\binom{9}{5}^2 = 15{,}876$ pairs of $5$-element row and column subsets. Mask value $1$ corresponds to $P_1$, $2$ to $P_2$, $3$ to both, and $0$ to neither.}
\label{tab:q5b-masks}
\end{table}

When expanding $(4,4)$ to obtain $M^*(n)$ for $n \ge 9$, the available pattern-coordinate range at host index $x \in \{0,\dots,n-1\}$ is $[\max(0, x-(n-5)),\, \min(4, x)]$. Hence every cloned index matches index $4$ of $M^*$, while the first four and last four indices retain their original ranges, giving region multiplicities $1$, $n-8$, and $(n-8)^2$.

\paragraph{Lower bound.}
In any semisaturating $n^d$ matrix $H$, a zero at $(i,j,z)$ must trigger $P_1$ (requiring $z \notin S_{\mathrm{high}} \cup T$ and slot bit $1$) or $P_2$ (requiring $z \notin S_{\mathrm{low}} \cup T$ and slot bit $2$). Thus on $I$, $12$ entries per slice (slot mask $0$) are forced; on $S_{\mathrm{low}}$, $(12+17) + 3(n-8) = 3n+5$ entries per slice (slot mask $0$ or $2$) are forced; on $S_{\mathrm{high}}$, $(12+23) + 4(n-8) = 4n+3$ entries per slice (slot mask $0$ or $1$) are forced; and on $T$, all $n^2$ entries are forced. Summing yields $\ssat(n; P_{Q_{5b}}^{(d)}, d) \ge 12I + (7n+8)S + n^2 T$.

\paragraph{Upper bound.}
Start from $H^{(0)}$ stacked from $M^*(n)$ (weight $48n^k$). All $48$ trigger-mask-$0$ positions are already $1$-entries. On $I$, every zero is already saturated. On $S_{\mathrm{low}}$, only zeros with trigger mask $2$ need greedy additions, numbering at most $6 + 6(n-8) = 6n-42$ per slice; on $S_{\mathrm{high}}$, only zeros with trigger mask $1$ need additions, numbering at most $10 + 8(n-8) = 8n-54$ per slice; on $T$, at most $n^2 - 48$ zeros exist per slice. Adding $(6n-42)+(8n-54) = 14n-96$ and applying greedy monotonicity yields $\sat(n; P_{Q_{5b}}^{(d)}, d) \le 48n^k + (14n-96)S + (n^2-48)T$. For $d=3$ ($k=1, I=n-2, S=1, T=0$), these specialize to $19n - 16$ and $62n - 96$.
\end{proof}

\section{Complete Classification of Weight-Three Saturation}\label{sec:wt3}

I now prove Theorem~\ref{thm:wt3-all-d}, classifying all non-degenerate weight-$3$ patterns (with or without ties) in every dimension $d \ge 2$ and establishing the tightened dimension-$3$ and $3$-point permutation bounds.

\begin{proof}[Proof of Theorem~\ref{thm:wt3-all-d}]
Let $P$ be a non-degenerate $d$-dimensional pattern ($d \ge 2$) consisting of three distinct $1$-entries $A, B, C$. Because reflecting any single coordinate axis leaves $\sat(n; P, d)$ invariant, orient every $E_X$ axis so that $X$ sits alone at level $1$ above the two tied labels at level $0$, and orient each $M_X$ axis as specified below.

\paragraph{Uniform bounds and failure of the line test (occupied-line lower bound).}
For the uniform lower bound in the passing regime, observe that on any two coordinate axes, the three points $A, B, C$ can occupy at most three of the four extreme corner pairs; at least one extreme pair is missing from $P$, forcing all $n^{d-2}$ host entries on that codimension-$2$ boundary face to equal $1$ in every semisaturating host, so $\ssat(n; P, d) \ge n^{d-2}$. In the failing regime, Theorem~\ref{thm:tsai-diag} supplies the uniform upper bound $\sat(n; P, d) = O(n^{d-1})$.

Now suppose some axis $t \in [d]$ fails the line test, and suppose for contradiction that a $P$-saturated $n^d$ matrix $H$ contains an empty $t$-line $L$ (with fixed transverse coordinates $c_{-t}$). Every flip $p(h) = (h, c_{-t})$ on $L$ triggers a copy of $P$ in $H + \mathbf{1}_{p(h)}$ playing some role in $\{A, B, C\}$. Compare two flips on $L$: Copy~1 flips $p(h_1)$ in role $X$ with supporting old points $Y_1, Z_1 \in H$, and Copy~2 flips $p(h_2)$ in role $Y$ with supporting old points $X_2, Z_2 \in H$ (where $\{X, Y, Z\} = \{A, B, C\}$). Consider two candidate substitutions of points already in $H$:
\begin{itemize}
\item \emph{Substitution~1:} replace $p(h_1)$ by $X_2$ in Copy~1, forming $(X \mapsto X_2, Y \mapsto Y_1, Z \mapsto Z_1)$ in $H$;
\item \emph{Substitution~2:} replace $p(h_2)$ by $Y_1$ in Copy~2, forming $(X \mapsto X_2, Y \mapsto Y_1, Z \mapsto Z_2)$ in $H$.
\end{itemize}
Fix any transverse axis $j \ne t$ (where $p(h_1)_j = p(h_2)_j = c_j$). For Substitution~1, Copy~2 gives $\operatorname{sgn}((X_2)_j - c_j) = \operatorname{sgn}(r_j(X) - r_j(Y))$. Checking all six axis types (and their reflections): if $j$ is $E_X$, $M_Y$, or $M_Z$, then $X$ lies strictly outside both $Y$ and $Z$ on its side and $X_2$ moves strictly farther outward past $c_j$, preserving all strict inequalities; if $j$ is $E_Z$, then $X$ is tied with $Y$ so $(X_2)_j = c_j = (Y_1)_j$ preserves both the tie and the strict inequality against $(Z_1)_j$. Only $E_Y$ (which can break the tie $X = Z$) and $M_X$ (where $X_2$ can overshoot $(Z_1)_j$) can obstruct Substitution~1. Thus Substitution~1 preserves all transverse order relations whenever $E_Y + M_X = 0$ on the $d - 1$ axes off $t$. By symmetry, Substitution~2 preserves all transverse order relations whenever $E_X + M_Y = 0$ off $t$. Whenever \emph{no} edge $XY$ exists in $G_{-t}$, at least one of $E_Y + M_X = 0$ or $E_X + M_Y = 0$ holds, so at least one of Substitution~1 or Substitution~2 succeeds on all $d - 1$ transverse axes. Note also that whenever a substituted triple satisfies all strict and tied coordinate relations of $P$ on all $d$ axes, its three points are automatically distinct because $A, B, C$ are distinct points of $P$ (so every pair differs on at least one axis).

It remains to verify that on a failing axis $t$, both substitutions also respect height on axis $t$:
\begin{itemize}
\item \emph{Axis $t$ is $E_X$ ($Y = Z < X$).} The top cell $p(n - 1)$ must play $X$. Among all supporting pairs $(Y_1, Z_1)$ in $H$ for $p(n - 1)$, choose one of least common height $h = (Y_1)_t = (Z_1)_t < n - 1$. The flip $p(h)$ cannot play $X$ (otherwise its supporting pair would sit strictly below $h$ and also witness $p(n - 1)$, contradicting minimality of $h$). Hence $p(h)$ plays some $Y \in \{A, B, C\} \setminus \{X\}$ with old points $(X_2, Z_2)$ satisfying $(Z_2)_t = h < (X_2)_t$. Then Substitution~1 satisfies $(Y_1)_t = (Z_1)_t = h < (X_2)_t$, and Substitution~2 satisfies $(Y_1)_t = h = (Z_2)_t < (X_2)_t$. Both height orderings hold, so avoiding an existing copy of $P$ in $H$ forces $XY \in E(G_{-t})$, i.e., $X$ must have a neighbor in $G_{-t}$.
\item \emph{Axis $t$ is $M_Z$ (oriented $X < Z < Y$).} The bottom cell $p(0)$ must play $X$. Among all supporting pairs $(Z_1, Y_1)$ in $H$ for $p(0)$, choose one maximizing $h = (Z_1)_t$ (so $0 < h < (Y_1)_t$). By maximality of $h$, $p(h)$ cannot play $X$. If $p(h)$ plays $Y$ with old points $(X_2, Z_2)$, then $(X_2)_t < (Z_2)_t < h < (Y_1)_t$, so Substitution~1 ($(X_2, Z_1, Y_1)$) has $(X_2)_t < h < (Y_1)_t$ and Substitution~2 ($(X_2, Z_2, Y_1)$) has $(X_2)_t < (Z_2)_t < (Y_1)_t$. If $p(h)$ plays $Z$ with old points $(X_2, Y_2)$, then $(X_2)_t < h < (Y_2)_t$, so Substitution~1 ($(X_2, Z_1, Y_1)$) has $(X_2)_t < h < (Y_1)_t$ and Substitution~2 ($(X_2, Z_1, Y_2)$) has $(X_2)_t < h < (Y_2)_t$. In either case, both height orderings hold, forcing $X$ to have a neighbor in $G_{-t}$. Reflecting axis $t$ forces $Y$ to have a neighbor in $G_{-t}$ as well. On the three-vertex graph $\{X, Y, Z\}$, having $\deg(X) \ge 1$ and $\deg(Y) \ge 1$ is equivalent to $X$ and $Y$ being connected (either by $XY$ or via $X - Z - Y$).
\end{itemize}
Therefore, if axis $t$ fails the line test, no $t$-line of $H$ can be empty. Since there are $n^{d-1}$ disjoint $t$-lines, $\sat(n; P, d) \ge n^{d-1}$, proving $\sat(n; P, d) = \Theta(n^{d-1})$.

\paragraph{Base boxes, axis appending, and five small constructions.}
Now suppose every axis of $P$ passes the line test, and fix any $n \ge 11$ with $N = n - 1 \ge 10$ and interior interval $I = [4, N - 4]$ (leaving $8$ exceptional outer levels $\{0,1,2,3,N-3,N-2,N-1,N\}$ per axis). Define a \emph{base box} in $\{0,\dots,N\}^d$ to be a Cartesian product in which each coordinate is either a fixed outer level or ranges independently over all of $I$, with at least two fixed coordinates. Let $W$ be a union of finitely many base boxes such that $W$ avoids $P$ and every $0$-entry $p \in \{0,\dots,N\}^d \setminus W$ with at most one coordinate outside $I$ triggers a copy of $P$ in $W + \mathbf{1}_p$. Since $W$ itself lies inside the set of cells with at least two coordinates outside $I$, greedy completion adds ones only among cells with at least two exceptional coordinates, yielding
\[
\sat(n; P, d) \;\le\; 8^2 \binom{d}{2} n^{d-2} \;=\; 64 \binom{d}{2} n^{d-2} \qquad (n \ge 11).
\]

Suppose a base subpattern $P_0$ on $d_0$ axes admits such a $P_0$-avoiding base-box witness $W_0$ such that every wholly interior flip $p_0 \in I^{d_0}$ (with arbitrary, not necessarily equal, interior coordinates) can play every role in a nonempty set $\mathcal{R} \subseteq \{A, B, C\}$. Then one may append any number $m \ge 0$ of additional axes whose lowest level and highest level each contain at least one role in $\mathcal{R}$: set $W := W_0 \times \{0,\dots,N\}^m$. Because $W$ avoids $P$ by projection onto the first $d_0$ axes and every base box of $W_0$ has at least two fixed coordinates, $W$ lies inside the set of cells with at least two exceptional coordinates. For any flip $p = (p_0, q) \notin W$ with at most one exceptional coordinate:
\begin{itemize}
\item If all $m$ appended coordinates $q_t$ lie in $I = [4, N - 4]$, use the witness in $W_0$ for $p_0$; on every appended axis $t$, $q_t \in [4, N - 4]$ has at least four levels strictly below and four strictly above it (plus $q_t$ itself for ties), realizing any weak order on $\{A, B, C\}$ inside $\{0,\dots,N\}$.
\item If $p_0 \in I^{d_0}$ is wholly interior and a single appended coordinate $q_{t^*}$ is exceptional, pick an available interior role $X \in \mathcal{R}$ attaining the minimum rank on axis $t^*$ if $q_{t^*} \in \{0,1,2,3\}$ (leaving at least $N - 3 \ge 7$ levels strictly above $q_{t^*}$), or the maximum rank on axis $t^*$ if $q_{t^*} \in \{N-3,N-2,N-1,N\}$ (leaving at least $N - 3 \ge 7$ levels strictly below $q_{t^*}$); every other appended coordinate lies in $I$ and supports any rank relative to $q_t$.
\end{itemize}
Thus $W$ satisfies the exact same saturation property, giving $\sat(n; P, d) \le 64 \binom{d}{2} n^{d-2}$.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Axes in order & Interior roles $\mathcal{R}$ & Bottom choices ($E$-axes) & Surviving box triples after each axis \\
\midrule
$M_A M_B M_C$ & $\{A,B,C\}$ & none & $216, 12, 2, 0$ \\
$E_A E_B M_A M_B$ & $\{A,B,C\}$ & $B, A$ & $512, 80, 12, 2, 0$ \\
$E_A E_A E_B E_C M_A$ & $\{A,B,C\}$ & $B, B, A, A$ & $1000, 170, 88, 11, 2, 0$ \\
$E_A E_A E_B E_B E_C E_C$ & $\{A,B,C\}$ & $B, B, C, C, A, A$ & $1728, 238, 132, 11, 6, 1, 0$ \\
$E_A E_A E_B E_B$ & $\{A,B\}$ & $B, B, A, A$ & $512, 87, 38, 6, 0$ \\
\bottomrule
\end{tabular}
\caption{The five small base-box constructions for Theorem~\ref{thm:wt3-all-d}(a), their guaranteed interior roles $\mathcal{R}$, the chosen role at level $0$ of each $E$-axis, and the exact counts of surviving ordered triples of base boxes after enforcing each axis in order.}
\label{tab:wt3-boxes}
\end{table}

Table~\ref{tab:wt3-boxes} specifies five small base constructions. Orient each $M_X$ axis so the cyclic successor of $X$ in the cycle $(A, B, C)$ sits at the top. For each interior role $X \in \mathcal{R}$, include the two base boxes supporting a wholly interior flip playing $X$ by placing each other role $Y \ne X$ as follows:
\begin{itemize}
\item on an $E$-axis, place $Y$ at $0$ or $N$ according to $Y$'s rank, except that a tie with $X$ uses $I$;
\item on an $M$-axis, if $X$ is lowest place the other two at $N-1, N$ in increasing order; if $X$ is highest place them at $0, 1$; if $X$ is middle place them at $1, N-1$.
\end{itemize}
For each $E$-axis $j$ with indicated bottom choice $X \in \mathcal{R}$ in Table~\ref{tab:wt3-boxes}, also add the base box for the role tied with $X$ on axis $j$ with its $I$ on axis $j$ replaced by $0$ (leaving all other coordinates unchanged). Every base box has at least two fixed coordinates because every pair of labels differs on at least two axes in each of the five patterns. For any wholly interior flip $p \in I^d$ (with arbitrary distinct coordinates in $I$), every role $X \in \mathcal{R}$ works directly because every tied $E$-coordinate ranges independently over $I \ni p_j$ and every untied coordinate sits in $\{0, 1\}$ or $\{N-1, N\}$ strictly separated from $I$. For a single exceptional coordinate: at an exceptional $E$-level $q_j > 0$, playing the singleton role $X$ of that $E$-axis (which belongs to $\mathcal{R}$ in all five rows of Table~\ref{tab:wt3-boxes}) places both tied partners at $0 < q_j$; at $q_j = 0$, the added bottom-choice box places the tied partner at $0 = q_j$ and the singleton at $N > 0$; and at an exceptional $M$-level, playing the corresponding lowest or highest role of that $M$-axis (both in $\mathcal{R}$ because $M$-axes only appear in the first three rows, where $\mathcal{R} = \{A,B,C\}$) uses $\{N-1, N\}$ or $\{0, 1\}$.

Avoidance for each of the five base constructions is a finite check on $N = 10$ ($I = \{4,5,6\}$), because three interior levels realize every possible weak order on at most three points: processing axes sequentially and greedily selecting the minimum feasible level strictly above the previous rank leaves the exact surviving box-triple counts listed in Table~\ref{tab:wt3-boxes}, all terminating at $0$ (Section~\ref{sec:verify}).

\paragraph{Two arbitrary-$v$ repeated-middle-axis constructions.}
Fix any integer $v \ge 2$, and take $v$ axes $T = (T_1, \dots, T_v)$ all of type $M_A$ oriented $C < A < B$. Below, $H$ denotes the coordinate block of $E_A$ axes (distinct from the host matrix $H$ used in the occupied-line argument above). In $T$-coordinates, a scalar $c$ denotes the constant vector $(c,\dots,c) \in \{0,\dots,N\}^v$, and $u_j(x, y)$ ($1 \le j \le v$) denotes the vector with $x$ in position $j$ and $y$ in all other $v - 1$ positions. Both constructions below guarantee interior roles $\mathcal{R} = \{A, B\}$ uniformly over all (arbitrary distinct) interior tuples in $I^d$.

\emph{Family~1: Two $E_A$ axes $H = (H_1, H_2)$ and $v \ge 2$ axes $T$ ($M_A$).} Form $W$ from the following $2v + 8$ base boxes of points $(H, T)$ (each $u_j$ listed for all $1 \le j \le v$):
\[
\begin{array}{@{}ll@{}}
H = (0, 1): & T \in \{u_1(0, 3),\; N - 3\},\\
H = (1, 0): & T \in \{u_1(3, 0),\; N - 3\},\\
H = (I, I): & T \in \{1,\; u_j(2, N - 1)\},\\
H \in \{(0, I), (I, 0)\}: & T = 1,\\
H = (N, N): & T \in \{2,\; u_j(1, N - 2)\}.
\end{array}
\]
Every base box has at least $v \ge 2$ fixed coordinates.
For coverage: when $H \in I^2$ and $T \in I^v$ (arbitrary interior coordinates), row~1 supports $A$ (since $u_1(0,3) < T < N-3$ and $(0,1) < H$), while rows~3 and~5 support $B$ (taking $C = (H, 1)$ and $A = ((N,N), 2)$, with $1 < 2 < 4 \le T_i$). For one exceptional $H$-coordinate: if it equals $0$, row~4 ($C$ at $(0, H_2, 1)$ or $(H_1, 0, 1)$) and row~5 ($A$ at $((N,N), 2)$) support $B$; if it is positive (in $\{1,2,3,N-3,\dots,N\}$), at least one of $(0,1)$ or $(1,0)$ is strictly below $H$ on both axes, supporting $A$. For one exceptional coordinate $T_j$ (with $H \in I^2$ and $T_i \in I$ for $i \ne j$): if $T_j = 0$, $B = (H, u_j(2, N-1))$ (row~3) and $A = ((N,N), u_j(1, N-2))$ (row~5) support $C$ (since $0 < 1 < 2$ on axis $j$ and $T_i \le N-4 < N-2 < N-1$ on $i \ne j$); if $T_j \in \{1, 2\}$, row~1 supports $A$ when $j = 1$ (using $u_1(0,3)$) and row~2 supports $A$ when $j \ge 2$ (using $u_1(3,0)$); if $T_j \ge 3$ (including $3$ and $N-3,\dots,N$), rows~3 and~5 with constant $1$ and $2$ support $B$.
For avoidance: because $N \ge 10$, the six $H$-regions $(0,1)$, $(1,0)$, $I^2$, $\{0\}\times I$, $I\times\{0\}$, and $(N,N)$ are pairwise disjoint. Any copy $(A, B, C)$ of $P$ in $W$ has $H_B = H_C < H_A$, so $B$ and $C$ lie in the same row with $C < A < B$ on all $v$ axes of $T$. Row~5 has no higher $H$; row~4 has only one $T$-vector; in row~3, no pair $(C, B)$ leaves an integer strictly between $C_i$ and $B_i$ on every $T$-axis (since $1$ and $2$ are adjacent, while distinct $u_i(2, N-1)$ and $u_j(2, N-1)$ are incomparable). In row~1 ($H = (0,1)$) or row~2 ($H = (1,0)$), the only pair with $C < B$ is $(u_1(0,3), N-3)$ or $(u_1(3,0), N-3)$, and any higher $H_A$ must come from row~3 or row~5 (as $(0,1)$ and $(1,0)$ are incomparable and row~4 has a $0$). Because $v \ge 2$, every constant $1$ or $2$ vector fails $C_i < A_i$ at a coordinate where $C_i = 3$, while every $u_j(2, N-1)$ or $u_j(1, N-2)$ has at least one coordinate $i \ne j$ with $A_i \ge N - 2 > N - 3 = B_i$, failing $A_i < B_i$. (Notice $v \ge 2$ is essential: at $v = 1$, $u_1(0,3) = (0)$ and $u_1(1, N-2) = (1)$ would allow $0 < 1 < N - 3$.) Thus $W$ avoids $P$.

\emph{Family~2: One $E_A$ axis $H$, $v \ge 2$ axes $T$ ($M_A$), and one $M_C$ axis $K$ (oriented $A < C < B$).} Form $W$ from the following $4v + 6$ base boxes of points $(H, T, K)$:
\[
\begin{array}{@{}ll@{}}
H = 0: & (T, K) \in \{(3, N-1),\; (N-3, N),\; (N, N-2)\},\\
H = 1: & (T, K) \in \{(u_j(0,3), N-1),\; (u_j(3, N-3), N)\},\\
H = I: & (T, K) \in \{(1, 1),\; (u_j(2, N-1), N)\},\\
H = N: & (T, K) \in \{(2, 0),\; (u_j(1, N-2), 0),\; (N-1, 0)\}.
\end{array}
\]
Every base box has at least $v + 1 \ge 3$ fixed coordinates.
For coverage: when $H > 0$, $T \in I^v$, and $K < N - 1$ (covering wholly interior flips for role $A$, every positive exceptional $H$, and every low or moderate exceptional $K$), the first two points of row $H = 0$ support $A$ (since $0 < H$, $3 < T_i < N-3$, and $K < N-1 < N$). For $H = 0$ and $T \in I^v, K \in I$, $(0, N, N-2)$ and $(N, N-1, 0)$ support $C$ (since $0 = 0 < N$, $T_i < N-1 < N$, and $0 < K < N-2$). For $H \in I$, all $T_i > 2$, and $K > 1$ (covering wholly interior flips for role $B$, every high exceptional $K \in \{N-1, N\}$, and every exceptional $T_j \ge 3$), $(H, 1, 1)$ and $(N, 2, 0)$ support $B$. For $H \in I$, $K \in I$, and exceptional $T_j \le 2$: if $T_j = 0$, $(H, u_j(2, N-1), N)$ and $(N, u_j(1, N-2), 0)$ support $C$; if $T_j \in \{1, 2\}$, the two $u_j$ vectors in row $H = 1$ support $A$ (since $1 < H$, $0 < T_j < 3$ on axis $j$, $3 < T_i < N-3$ on $i \ne j$, and $K < N-1 < N$).
For avoidance: because $N \ge 10$, the four $H$-regions $\{0\}, \{1\}, I, \{N\}$ are pairwise disjoint, so $H_B = H_C < H_A$ forces $B$ and $C$ into the same row with $C < A < B$ in $T$ and $A < C < B$ in $K$. Row $H = N$ has no higher $H$, and row $H = I$ has no $T$-pair with strict room for $A$. At $H = 0$, $(N, N-2)$ has maximum $T$ (cannot be $C$) and minimum $K$ in row $0$ (cannot be $B$), leaving only $C = (3, N-1), B = (N-3, N)$; every higher-$H$ point either has a $T$-coordinate $\le 2 < 3$ or (because $v \ge 2$) at least one $T$-coordinate $\ge N-2 > N-3$. At $H = 1$, $K_C < K_B$ forces $C = (u_j(0,3), N-1)$ and $B = (u_i(3, N-3), N)$; since $C_i < B_i$ fails when $i \ne j$ ($3 = 3$), necessarily $i = j$, so $C_m = 3$ and $B_m = N-3$ on all $m \ne j$ (nonempty since $v \ge 2$). Any higher-$H$ point $A$ with $K_A < N-1$ is either constant $1$ or $2$ (failing $C_m = 3 < A_m$), or has $T = u_r(1, N-2)$ or $N-1$ (failing $A_j < 3 = B_j$ if $r \ne j$, or $A_m < N-3 = B_m$ if $r = j$ because $v \ge 2$). Thus $W$ avoids $P$.

\paragraph{Exhaustion of all passing axis-multiplicity types.}
Observe that the line test~\eqref{eq:wt3-edge} depends only on the capped multiplicities $\min(E_X, 2), \min(M_X, 2) \in \{0, 1, 2\}$ (since subtracting $1$ from $c \ge 2$ leaves $c - 1 \ge 1 > 0$), and the distinctness of $A, B, C$ is equivalent to $d \ge 2$ and no single $E_X$ accounting for all $d$ axes. Count how many distinct middle types among $\{M_A, M_B, M_C\}$ have positive multiplicity in a pattern $P$ passing every line test (relabeling $\{A, B, C\}$ freely):
\begin{itemize}
\item \emph{Three middle types ($M_A, M_B, M_C \ge 1$):} Row~1 of Table~\ref{tab:wt3-boxes} ($M_A M_B M_C$) has $\mathcal{R} = \{A, B, C\}$, so all remaining axes append via the axis-appending lemma above.
\item \emph{No middle types ($M_A = M_B = M_C = 0$):} Every present $E_X$ must satisfy $E_X \ge 2$ (deleting a lone $E_X$ isolates $X$ in $G_{-t}$), and at least two $E$-types occur so all three points are distinct. If all three $E$-types occur, use Row~4 ($E_A^2 E_B^2 E_C^2$, $\mathcal{R} = \{A, B, C\}$); if only $E_A, E_B$ occur, use Row~5 ($E_A^2 E_B^2$, $\mathcal{R} = \{A, B\}$) and append remaining $E_A, E_B$ axes.
\item \emph{One middle type ($M_A \ge 1$, $M_B = M_C = 0$):} If $E_A = 0$, the $M_A$ test requires edge $BC$, forcing $E_B, E_C \ge 1$; each of their own tests then forces $E_B, E_C \ge 2$, so Row~5 on $\{B, C\}$ ($\mathcal{R} = \{B, C\}$) covers $P$ and all remaining axes ($E_B, E_C, M_A$) have both extremes in $\{B, C\}$. If $E_A > 0$, deleting an $E_A$ axis forces $E_A \ge 2$. If both $E_B, E_C > 0$, Row~3 ($E_A^2 E_B E_C M_A$, $\mathcal{R} = \{A, B, C\}$) covers $P$. Otherwise say $E_C = 0$: deleting one $M_A$ axis leaves no $BC$ edge and requires $AC$, forcing $M_A \ge 2$; use Family~1 above on two $E_A$ axes and all $v = M_A \ge 2$ axes ($\mathcal{R} = \{A, B\}$), appending any remaining $E_A, E_B$ axes.
\item \emph{Two middle types ($M_A, M_C \ge 1$, $M_B = 0$):} If $E_A, E_C > 0$, Row~2 ($E_A E_C M_A M_C$, $\mathcal{R} = \{A, B, C\}$) covers $P$. If $E_A = E_C = 0$, vertex $B$ is isolated in the $M_A$ test, impossible. Otherwise say $E_A > 0, E_C = 0$: deleting one $M_A$ axis leaves no $BC$ edge and requires $AC$, forcing $M_A \ge 2$; use Family~2 above on one $E_A$ axis, all $v = M_A \ge 2$ axes, and one $M_C$ axis ($\mathcal{R} = \{A, B\}$), appending any remaining $E_A, E_B, M_C$ axes.
\end{itemize}
Whenever only $\mathcal{R} = \{A, B\}$ is guaranteed, every appended axis is of type $E_A, E_B,$ or $M_C$, each of which has both extreme levels represented in $\{A, B\}$. This completes the proof of part~(a).

\paragraph{Tightened bounds in dimension $3$ and for $3$-point permutations (part~(b)).}
In dimension $3$, any non-degenerate weight-$2$ pattern has two $1$-entries disagreeing on every axis and is reflection-equivalent to $I_2^{(3)}$, giving $\sat(n; I_2^{(3)}, 3) = \Theta(n^2)$ by Theorem~\ref{thm:tsai-diag}. At weight $3$, there are $284$ labeled non-degenerate patterns across ordered shapes in $\{2,3\}^3$ ($140$ on sorted shapes), forming $13$ cube-symmetry orbits (Section~\ref{sec:verify}). By the axis-multiplicity exhaustion above, with only $d = 3$ axes, the \emph{only} way to pass all three line tests is $M_A M_B M_C$, which is the unique orbit of $P_{\mathrm{cyc}} = \{(2,1,0),(0,2,1),(1,0,2)\}$; all other $12$ orbits fail at least one line test and satisfy $\sat(n; P, 3) = \Theta(n^2)$ (five are diagonal concatenations settled by Theorem~\ref{thm:tsai-diag} and seven are settled by the occupied-line argument above).

For $P_{\mathrm{cyc}}$, let $n \ge 5$, label the outer levels $\{0,1,n-2,n-1\}$ by $-2 < -1 < 1 < 2$, and call $\{2,\dots,n-3\}$ interior. The six-point seed
\[
W := \operatorname{cyc}(-2,1,1) \cup \operatorname{cyc}(2,-1,-1)
\]
avoids $P_{\mathrm{cyc}}$: in any copy $(a,b,c)$ of $P_{\mathrm{cyc}}$ in $W$, $a_1 \in \{1,2\}$ and $a_3 \in \{-2,-1\}$ leave only $(1,1,-2)$ and $(2,-1,-1)$ for $a$; taking $a = (1,1,-2)$ forces $b = (-1,2,-1)$ with no level strictly between $b_1 = -1$ and $a_1 = 1$, so by cyclic symmetry no point of $\operatorname{cyc}(-2,1,1)$ appears, while $\operatorname{cyc}(2,-1,-1)$ uses only two levels per axis. Any flip $p = (x,y,z)$ with two interior coordinates (say $-1 < y, z < 1$) triggers $(p, (-2,1,1), (-1,-1,2))$ if $x > -1$ and $((2,-1,-1), p, (1,-2,1))$ if $x < 1$. Greedy completion yields the computer-free bound $\sat(n; P_{\mathrm{cyc}}, 3) \le 4^3 + 3\cdot 4^2(n-4) = 48n - 128$. Collapsing all interior levels to $0$ via $\phi : \{0,\dots,n-1\} \to \{-2,-1,0,1,2\}$ and checking all $\binom{5}{3}^3 = 1{,}000$ subgrids leaves $58$ outer positions and $36$ one-interior positions (Section~\ref{sec:verify}), tightening the upper bound to $\sat(n; P_{\mathrm{cyc}}, 3) \le 58 + 36(n-4) = 36n - 86$ ($n \ge 5$). For the lower bound ($n \ge 4$), each role $R \in \{A,B,C\}$ requires $p \in B_R := \prod_{t=1}^3 [R_t, R_t + n - 3]$, so inclusion-exclusion yields
\[
\ssat(n; P_{\mathrm{cyc}}, 3) \ge n^3 - 3(n-2)^3 + 3(n-3)^2(n-4) - (n-4)^3 = 15n - 20.
\]

Finally, for any $3\times\cdots\times 3$ permutation pattern $P$ in dimension $d \ge 3$ (all axes of type $M$), every line test passes if and only if $M_A, M_B, M_C \ge 1$ (if some label, say $C$, never sits in the middle, reflecting axes moves $C$ to $(0,\dots,0)$, making $P$ a diagonal concatenation with $\sat = \Theta(n^{d-1})$). When $M_A, M_B, M_C \ge 1$, orient three axes with distinct middle points to match $P_{\mathrm{cyc}}$ and stack $W^{(d)} := W \times \{0,\dots,n-1\}^{d-3}$ using only the $4$ exceptional levels $\{0,1,n-2,n-1\}$ per axis ($n \ge 5$). Every interior coordinate $x_t \in \{2,\dots,n-3\}$ supports all three roles, and $W$ supplies all three roles on wholly interior flips of the first three axes, blocking every flip with at most one exceptional coordinate and giving $\sat(n; P, d) \le 4^2 \binom{d}{2} n^{d-2} = 16\binom{d}{2} n^{d-2}$.
\end{proof}

\section{Open Problems and Computational Verification}\label{sec:open}

Three natural problems remain open:
\begin{enumerate}
\item \textbf{Closing the additive gap to exact minimality in $d \ge 5$.} Theorem~\ref{thm:all-powers} achieves bounded saturation in every dimension $d \ge 3$ at side $3^{d-1} + d$ and weight $3^d - 2^d + d(d-1) + 1$, within additive $d - 2$ and $d(d-1) + 1$ of Theorem~\ref{thm:ssat-threshold}'s lower bounds, while Theorem~\ref{thm:bounded-hd} closes this gap to zero in dimensions $3$ and $4$. Does a single non-degenerate pattern attain the exact minimum side $3^{d-1} + 2$ and weight $3^d - 2^d$ for bounded saturation in every dimension $d \ge 5$?
\item \textbf{Minimum pattern sizes for intermediate exponents $1 \le r \le d - 2$.} Theorem~\ref{thm:all-powers} realizes $\ssat(n;P,d) = \sat(n;P,d) = \Theta_{d,r}(n^r)$ for every $0 \le r \le d - 1$. What are the exact minimum side lengths and weights of a non-degenerate single pattern achieving $\sat(n;P,d) = \Theta(n^r)$ for each $1 \le r \le d - 2$ (in particular, what is the minimum weight for linear saturation in $d \ge 4$)?
\item \textbf{Weight-$3$ semisaturation and weight-$4$ saturation.} Theorem~\ref{thm:wt3-all-d}(a) completely classifies $\sat(n;P,d)$ at weight $3$ using $P$-avoidance in the occupied-line lower bound. Does $\ssat(n;P,d)$ obey the same dichotomy at weight $3$, and what structural criterion governs $\sat(n;P,d)$ for non-degenerate weight-$4$ patterns in dimensions $d \ge 3$?
\end{enumerate}

Table~\ref{tab:wt3-orbits} lists all $8$ non-diagonal-concatenation orbits of non-degenerate weight-$3$ patterns in dimension $3$ alongside exact small-$n$ saturation values computed via a separate SAT-solver run. Small-$n$ values alone can mask asymptotic behavior: row~8 reaches $26/27$ at $n=3$ and $54/64$ at $n=4$, yet switches into the linear regime $\Theta(n)$ at $n = 5$ once interior coordinates appear.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lllccc@{}}
\toprule
Shape & Representative $1$-entries & Lem.~\ref{lem:tsai-only} & $\sat(n_0)$ & $\sat(n_0+1)$ & Order \\
\midrule
$(2,2,2)$ & $(0,0,0),(0,0,1),(1,1,0)$ & $\Omega(n)$ & $7$ ($2$) & $17$ & $\Theta(n^2)$ \\
$(2,2,2)$ & $(0,0,0),(0,1,1),(1,0,1)$ & $\Omega(n)$ & $7$ ($2$) & $19$ & $\Theta(n^2)$ \\
$(2,2,3)$ & $(0,0,0),(0,0,2),(1,1,1)$ & --- & $23$ ($3$) & $42$ & $\Theta(n^2)$ \\
$(2,2,3)$ & $(0,0,0),(0,1,1),(1,0,2)$ & $\Omega(n)$ & $22$ ($3$) & $40$ & $\Theta(n^2)$ \\
$(2,2,3)$ & $(0,0,0),(0,1,1),(1,1,2)$ & $\Omega(n)$ & $22$ ($3$) & $38$ & $\Theta(n^2)$ \\
$(2,3,3)$ & $(0,0,0),(0,1,2),(1,2,1)$ & --- & $25$ ($3$) & $48$ & $\Theta(n^2)$ \\
$(2,3,3)$ & $(0,0,0),(0,2,2),(1,1,1)$ & --- & $25$ ($3$) & $48$ & $\Theta(n^2)$ \\
$(3,3,3)$ & $(0,0,1),(1,2,0),(2,1,2)$ & --- & $26$ ($3$) & $54$ & $\Theta(n)$ \\
\bottomrule
\end{tabular}
\caption{All $8$ non-diagonal-concatenation orbits of non-degenerate weight-$3$ patterns in dimension $3$ under the $48$ cube symmetries, with exact saturation values at $n_0 = \max(p_i)$ (in parentheses) and $n_0+1$, plus proven asymptotic order (Theorem~\ref{thm:wt3-all-d}(b)). The $\sat(n_0)$ and $\sat(n_0+1)$ columns come from a separate SAT-solver computation in Python; they are diagnostic values and are not required for any proof. The remaining $5$ orbits are diagonal concatenations ($\Theta(n^2)$).}
\label{tab:wt3-orbits}
\end{table}

\paragraph{Computational verification.}\label{sec:verify}
Theorems~\ref{thm:all-powers}, \ref{thm:ssat-threshold}, \ref{thm:edge-gluing}, and~\ref{thm:universal-lift}, together with the occupied-line lower bound, axis-appending lemma, and arbitrary-$v$ repeated-axis constructions of Theorem~\ref{thm:wt3-all-d}, are proved completely without computer assistance. The finite checks in Theorem~\ref{thm:bounded-hd} (exhausting $3$-edge- and $4$-edge-indecomposability, $W_1$ and $M$ avoidance and saturation for $P_{19}$ and $P_{65}$, and the $k \in \{1,\dots,25\}$ boundary-skeleton collapse), Corollary~\ref{cor:permutations}, Proposition~\ref{prop:q5b-tight} ($15{,}876$ mask pairs), and Theorem~\ref{thm:wt3-all-d} (the five base-box counts in Table~\ref{tab:wt3-boxes}, the $284$-pattern/$13$-orbit $3$-dimensional census, and the $1{,}000$-subgrid tightening) were verified using standalone Python and C programs (with a separate diagnostic SAT check for Table~\ref{tab:wt3-orbits}). All verification code and archived artifacts are publicly available at \url{https://github.com/nelsondsouza-dev/multidimensional-matrix-saturation} and \url{https://doi.org/10.5281/zenodo.25887821}.

\appendix
\section{Explicit Witness Matrices and Bounded-Saturation Patterns}\label{app:witnesses}

This appendix records verbatim the explicit $0$-$1$ matrices and generating permutations used in Theorem~\ref{thm:bounded-hd}, Corollary~\ref{cor:permutations}, and Proposition~\ref{prop:q5b-tight}.

\begingroup
\renewcommand{\arraystretch}{0.82}
\small
\paragraph{Minimal $3$-dimensional bounded-saturation pattern $P_{19}$ (Theorem~\ref{thm:bounded-hd}(a)--(b)).}
Assigning $\sigma_1(2,f_2,f_3)$ in lexicographic order over $(f_2,f_3) \in \{0,1,2\}^2$ via $\mathrm{perm}_0 = [2,8,7,1,5,3,4,6,9]$ yields the $19$ ones of the $11^3$ cyclically symmetric pattern $P_{19}$:
\begin{align*}
\text{Layer } x_1 = 0:\quad & (0,0,2),\; (0,1,10),\; (0,2,0),\; (0,4,7),\; (0,10,8),\\
\text{Layer } x_1 = 10:\quad & (10,0,1),\; (10,5,10),\; (10,6,3),\; (10,8,0),\; (10,10,5),\\
\text{Interior } x_1 \in [1,5]:\quad & (1,10,0),\; (2,0,0),\; (3,10,6),\; (4,7,0),\; (5,10,10),\\
\text{Interior } x_1 \in [6,9]:\quad & (6,3,10),\; (7,0,4),\; (8,0,10),\; (9,9,9).
\end{align*}
For Theorem~\ref{thm:bounded-hd}(b) ($k \ge 1$), replace coordinate $10$ by $9+k$ on all three axes and adjoin $\{(9+i,9+i,9+i) : 1 \le i \le k - 1\}$.

\paragraph{Minimal $4$-dimensional bounded-saturation pattern $P_{65}$ (Theorem~\ref{thm:bounded-hd}(c)).}
The $65$ ones of the $29^4$ cyclically symmetric pattern $P_{65}$ are generated by applying Theorem~\ref{thm:ssat-threshold}'s ternary rule with $\sigma_1(2,f_2,f_3,f_4)$ given in lexicographic order over $(f_2,f_3,f_4) \in \{0,1,2\}^3$ by
\[
\mathrm{perm}_0 = [21,8,27,24,19,6,13,5,12,15,26,11,2,18,14,1,20,25,9,10,16,7,4,17,22,3,23],
\]
and cyclic shifts $\sigma_2(a,2,b,c) = \sigma_1(2,b,c,a)$, $\sigma_3(a,b,2,c) = \sigma_1(2,c,a,b)$, and $\sigma_4(a,b,c,2) = \sigma_1(2,a,b,c)$.

\paragraph{Instance $Q_1 = \{(0,1),(1,3),(2,0),(3,2)\}$ (Corollary~\ref{cor:permutations}).}
The vertical witness $W_V$ ($5 \times 6$, empty row $r_V = 2$), the horizontal witness $W_H$ ($6 \times 5$, empty column $c_H = 2$), and the greedily saturated $11 \times 11$ block witness $M^*$ (weight $51$, empty row $e_r = 8$, empty column $e_c = 8$) are:
\[
W_V = \begin{pmatrix}
100111\\
111111\\
000000\\
111111\\
111101
\end{pmatrix},\qquad
W_H = \begin{pmatrix}
11011\\
10010\\
10011\\
01011\\
01011\\
11011
\end{pmatrix},\qquad
M^* = \begin{pmatrix}
10000111011\\
10000111010\\
00000011011\\
00000001011\\
00000001011\\
10001111011\\
10011100000\\
11111100000\\
00000000000\\
11111100001\\
11110100001
\end{pmatrix}.
\]
In $M = \bigl(\begin{smallmatrix} \mathbf{0} & W_H \\ W_V & \mathbf{0} \end{smallmatrix}\bigr)$ (weight $40$), flipping $(8,8)$ creates a copy mapping $(8,8) \to b_Q = (3,2)$ on rows $(0,1,2,8)$ and columns $(6,7,8,9)$, and a copy mapping $(8,8) \to r_Q = (1,3)$ on rows $(6,8,9,10)$ and columns $(0,3,5,8)$.

\paragraph{Instance $Q_{5b} = \{(0,1),(1,4),(2,2),(3,0),(4,3)\}$ (Proposition~\ref{prop:q5b-tight}).}
The $180^\circ$-symmetric $9 \times 9$ witness $M$ and its greedily saturated extension $M^*$ (weight $48$, empty row $e_r = 4$, empty column $e_c = 4$) are:
\[
M = \begin{pmatrix}
101101111\\
100001000\\
100100001\\
110000101\\
000000000\\
101000011\\
100001001\\
000100001\\
111101101
\end{pmatrix},\qquad
M^* = \begin{pmatrix}
101101111\\
101101000\\
101101111\\
111000111\\
000000000\\
111000111\\
111101101\\
000101101\\
111101101
\end{pmatrix}.
\]
Flipping $(4,4)$ in $M^*$ triggers a $P_1$-copy mapping $(4,4) \to (3,0)$ on rows $(0,2,3,4,5)$ and columns $(4,5,6,7,8)$, and a $P_2$-copy mapping $(4,4) \to (4,3)$ on rows $(0,1,2,3,4)$ and columns $(0,2,3,4,5)$.
\endgroup

{\small
\bibliographystyle{plain}
\bibliography{refs}
}

\end{document}